\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  english,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} 
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{mathrsfs}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{\newcommand{\xmpquote}[1]{#1}}{}
\makeatother
\hypersetup{
  pdftitle={Prescribed Eigenvalues in Power Bands of Finite Prime-Cover Graphs},
  pdfauthor={Idris Ali Shaik},
  pdflang={en},
  pdfkeywords={\xmpquote{prime-cover graph}, \xmpquote{ordered
eigenvalues}, \xmpquote{spectral graph theory}, \xmpquote{prime number
theorem}, \xmpquote{density-one estimates}},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Prescribed Eigenvalues in Power Bands of Finite Prime-Cover
Graphs}
\author{Idris Ali
Shaik\thanks{Independent researcher, Dubai, United Arab Emirates. Email: \href{mailto:shaikidris@apache.org}{shaikidris@apache.org}. ORCID: \href{https://orcid.org/0009-0009-9699-9712}{0009-0009-9699-9712}.}}
\date{}

\begin{document}
\maketitle

\section*{Abstract}\label{abstract}
\addcontentsline{toc}{section}{Abstract}

Let \(G_X\) be the graph on the positive integers at most \(X\), with an
edge between \(n\) and \(np\) whenever \(p\) is prime and \(np\le X\).
Write \(\lambda_1(X)\ge\lambda_2(X)\ge\cdots>0\) for its positive
adjacency eigenvalues, counted with multiplicity. We prove that, for
every fixed \(21/61<\theta<1/2\) and every integer
\(X^\theta/\log X\le a\le X^\theta\), \[
 \lambda_a(X)^2=\pi(X/a)+O_\theta\!\left(\frac a{\log X}\right),
\] where \(\pi\) is the prime-counting function. This identifies the
eigenvalue at the prescribed rank \(a\) throughout a polynomially
growing band of centres. For every \(0<\theta<1/2\), ordered mean-square
bounds give a weaker estimate outside \(o(X^\theta)\) centres below
\(X^\theta\). When \(1/3<\theta<1/2\), the same \(O_\theta(a/\log X)\)
error holds outside \(o(X^\theta)\) centres using only global prime
estimates. The results extend to deletion of any fixed finite set of
prime directions.

Edges labelled by primes exceeding \(\sqrt X\) form disjoint stars.
Retaining their first-exit interactions gives local comparison operators
and a family of approximate eigenvectors. Bounds on their overlaps and
residuals control eigenvalue counts across clusters, allowing ranks to
be recovered where the global perturbation bound no longer separates
neighbouring star levels. The Baker--Harman--Pintz lower bound and the
Brun--Titchmarsh upper bound supply the short-interval prime counts used
in the uniform every-centre theorem.

\section{Introduction}\label{introduction}

For \(X\ge1\), we study the graph on the positive integers at most \(X\)
in which two vertices are joined when their ratio is prime. Its edges
are

\[
 n\longleftrightarrow np,
 \qquad p\text{ prime},\quad np\le X.
\tag{1.1}
\]

These are the cover relations of divisibility, so the graph is the Hasse
diagram of the divisibility poset on \(\{1,\ldots,\lfloor X\rfloor\}\).
Splitting the edges at \(Y=\lfloor\sqrt X\rfloor\) gives an explicit
reference spectrum. An integer at most \(X\) cannot contain two distinct
prime factors larger than \(Y\), so the edges labelled by \(p>Y\) form
disjoint stars. The star centred at \(a\le Y\) has degree

\[
 d_{a,X}=\pi(X/a)-\pi(Y)
\tag{1.2}
\]

and positive eigenvalue \(\mu_a=\sqrt{d_{a,X}}\). Writing \(j(a)=a\) for
the arithmetic rank in the undeleted graph, this suggests the ordered
profile

\[
 \lambda_{j(a)}(X)^2\approx \pi(X/a).
\tag{1.3}
\]

The companion paper {[}15{]} treats fixed centres. The first-order
interaction of a star mode with the small-prime adjacency vanishes,
allowing the remaining eigenvalue correction to be evaluated through
constant order. That work also proves localization of the corresponding
eigenvectors. Here the centre grows as a power of \(X\), and we seek the
eigenvalue at its prescribed global rank. Comparing the smooth
adjacent-star gap \(\mu_a/a\) with the global perturbation norm gives
the scale \(a\asymp X^{1/6}\). Beyond this scale, that comparison no
longer establishes separation of neighbouring levels. We recover the
ranks by comparing families of approximate eigenvectors and counting
eigenvalues across spectral clusters.

We state the result with a fixed finite set \(S\) of deleted primes. Put

\[
 V_S(X)=\{n\le X:p\nmid n\text{ for every }p\in S\},
\]

and let \(A_{S,X}\) be the adjacency matrix of (1.1) on \(V_S(X)\), with
only prime labels outside \(S\). Write

\[
 \pi_S(t)=\#\{p\le t:p\text{ prime},\ p\notin S\},
\]

and enumerate the allowed positive integers as \(a_1<a_2<\cdots\).
Equivalently,

\[
 j_S(a)=\#\{n\le a:n\in V_S(\infty)\}
\tag{1.4}
\]

is the one-based arithmetic rank of an allowed centre \(a\). The
positive eigenvalues of \(A_{S,X}\), counted with multiplicity, are
denoted by \(\lambda_1(A_{S,X})\ge\lambda_2(A_{S,X})\ge\cdots>0\).

For \(Y=\lfloor\sqrt X\rfloor\), define

\[
 d_{S,X}(c)=\pi_S(X/c)-\pi_S(Y)
\tag{1.5}
\]

when \(c\le Y\), and set it equal to zero when the corresponding star is
inactive. For an active centre \(a\), put

\[
 r_{q,X}(a)=\frac{d_{S,X}(aq)}{d_{S,X}(a)},
 \qquad
 s_{q,X}(a)=\frac{d_{S,X}(a/q)}{d_{S,X}(a)},
\tag{1.6}
\]

where \(q\le Y\) is an allowed prime in the first expression and
\(q\mid a\) is prime in the second. Inactive up-stars have
\(r_{q,X}(a)=0\). For the ranges below, all nonzero denominators are
separated from zero once \(X\) is sufficiently large. Define the
first-exit correction

\[
 \boxed{
 M_{S,a,X}
 =4\sum_{\substack{q\le Y\\q\notin S}}
   \frac{r_{q,X}(a)}{1-r_{q,X}(a)}
 +\sum_{\substack{q\mid a\\q\ {\rm prime}}}
   \frac{5-s_{q,X}(a)}{1-s_{q,X}(a)}.}
\tag{1.7}
\]

Our main theorem identifies every prescribed ordered eigenvalue in a
terminal power band below the square-root boundary.

\subsection{Theorem 1.1 -- prescribed eigenvalues in a terminal power
band}\label{theorem-1.1-prescribed-eigenvalues-in-a-terminal-power-band}

Fix a finite set \(S\) of primes and

\[
 \frac{21}{61}<\theta<\frac12.
\]

There is a constant \(C_{S,\theta}\) such that, for all sufficiently
large \(X\), every allowed centre \[
 \frac{X^\theta}{\log X}\le a\le X^\theta
\] obeys

\[
 \boxed{
 \left|\lambda_{j_S(a)}(A_{S,X})^2
 -\pi_S(X/a)-M_{S,a,X}\right|
 \le C_{S,\theta}\,\frac a{\log X}.}
\tag{1.8}
\]

Since \(M_{S,a,X}\ll_{S,\theta}\log X=o(a/\log X)\) uniformly on the
terminal band, the correction is smaller than the stated error. The same
estimate therefore has the following equivalent form.

\subsection{Corollary 1.2}\label{corollary-1.2}

Under the hypotheses of Theorem 1.1, every allowed centre in the
terminal band satisfies

\[
 \boxed{
 \lambda_{j_S(a)}(A_{S,X})^2
 =\pi_S(X/a)
 +O_{S,\theta}\!\left(\frac a{\log X}\right).}
\tag{1.9}
\]

Among all allowed centres \(a\le X^\theta\), the only centres not
covered by (1.8)--(1.9) lie in the explicit initial segment
\(a<X^\theta/\log X\), whose size is

\[
 O_{S,\theta}\!\left(\frac{X^\theta}{\log X}\right).
\]

Ordered mean-square estimates give a density-one result throughout
\(0<\theta<1/2\).

\subsection{Theorem 1.3 -- density-one estimate on sub-square-root power
bands}\label{theorem-1.3-density-one-estimate-on-sub-square-root-power-bands}

Fix a finite set \(S\) of primes and \[
 0<\theta<\frac12.
\] Then there is an exponent \(D=D(S,\theta)\) such that, outside
\(o_{S,\theta}(X^\theta)\) allowed centres \(a\le X^\theta\), \[
 \begin{aligned}
 \lambda_{j_S(a)}(A_{S,X})^2
 ={}&\pi_S(X/a)+M_{S,a,X}\\
 &+O_{S,\theta}\!\left(
 \frac a{\log X}
 +(\log X)^D\sqrt{\frac X{a\log X}}\right).
 \end{aligned}
\tag{1.10}
\] More precisely, for each fixed \(R>0\), \(D\) may be chosen depending
on \(S,\theta,R\) so that the terminal-band exceptions number
\(O_{S,\theta,R}(X^\theta/(\log X)^R)\). Counting all centres below
\(X^\theta\) additionally omits the initial segment
\(a<X^\theta/\log X\). On every retained dyadic band the error is
\(o(\pi_S(X/a))\).

Two perturbative estimates provide the comparison scales. The star
forest and Weyl's inequality give, for every fixed \(0<\theta<1/2\), \[
 \sup_{a\le X^\theta}
 \left|
 \frac{\lambda_{j_S(a)}(A_{S,X})^2}{\pi_S(X/a)}-1
 \right|
 \ll_{S,\theta}X^{-(1-2\theta)/4}.
\tag{1.11}
\] This is Proposition 2.3. On a dyadic terminal band
\(a\asymp X^\theta\), its squared-error scale is
\(X^{3/4-\theta/2}/\log X\). Theorem 1.1 reduces that scale to
\(X^\theta/\log X\), an improvement by the factor \[
 X^{3(1-2\theta)/4}.
\] A positive-star prefix and a separated-complement Schur bound give
the stronger benchmark \(O_{S,\theta}(\sqrt X/\log X)\) in Proposition
2.4. The table compares both benchmarks with the results of this paper.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Estimate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Centres covered
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Squared-error scale on \(a\asymp X^\theta\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Raw Weyl, Proposition 2.3 & Every centre, \(0<\theta<1/2\) &
\(X^{3/4-\theta/2}/\log X\) \\
Positive-star block, Proposition 2.4 & Every terminal-band centre,
\(0<\theta<1/2\) & \(\sqrt X/\log X\) \\
Theorem 1.1 & Every terminal-band centre, \(21/61<\theta<1/2\) &
\(X^\theta/\log X\) \\
Theorem 1.3 & Density one, \(0<\theta<1/2\) &
\(X^\theta/\log X+(\log X)^D X^{(1-\theta)/2}/\sqrt{\log X}\) \\
Corollary 10.3 & Every terminal-band centre, \(0<\theta<1/2\) &
\(X^\theta/\log X+(\log X)^{C'}[X^{(1-\theta)/2}+X^{1/4+\theta/2}]/\sqrt{\log X}\) \\
\end{longtable}
}

Theorem 1.3 improves the positive-star block scale by a positive power
for every fixed \(0<\theta<1/2\), as quantified below. Corollary 10.3
gives a weaker every-centre improvement on the same full range.

\subsection{Corollary 1.4 -- density-one improvement over the block
baseline}\label{corollary-1.4-density-one-improvement-over-the-block-baseline}

Put \[
 \delta_0=\min\!\left\{
 \frac12-\theta,\quad \frac\theta2
 \right\}>0.
\] Then, for every \(0<\delta<\delta_0\), outside
\(o_{S,\theta}(X^\theta)\) allowed centres \(a\le X^\theta\), \[
 \boxed{
 \left|\lambda_{j_S(a)}(A_{S,X})^2
 -\pi_S(X/a)-M_{S,a,X}\right|
 \ll_{S,\theta,\delta}
 X^{1/2-\delta}.}
\tag{1.12}
\] The exponent comparison follows from Theorem 1.3 and is proved in
Section 10.

Equation (1.8) identifies the eigenvalue at the specific position
\(j_S(a)\). We recover this rank by comparing eigenvalue counts across
clusters with the ordered energies of the local comparison operators,
called molecules below. Two-sided short-interval prime counts control
the arithmetic ordering at the required width.

The target width also explains why this collective step is necessary. On
a dyadic band \(a\asymp B\), the smooth PNT profile has mean spacing
between its squared targets \[
 \asymp_{S,\theta}\frac{X}{B^2\log X},
\] whereas the error in (1.8) is \(B/\log X\). Thus one theorem-sized
window contains approximately \[
 K_B=\frac{B^3}{X}
\] model levels. For \(B=X^{\theta+o(1)}\) with \(\theta>1/3\), this
number tends to infinity. The error windows overlap, so we use threshold
counts across clusters of \(K_B\) labels to recover the prescribed
ranks. The mean spacing here is the derivative scale of the smooth PNT
profile; consecutive discrete prime-counting targets may coincide.

The same argument has a counting form. Corollary 9.4 shows that a
buffered interval of terminal-band centres and its corresponding
arithmetic energy window contain the same number of modes up to
\(O(B^3/X)\) boundary labels.

The proof begins with a two-stage Schur comparison between the full
graph and the one-exit compression (Section 3). This comparison holds
throughout \(a\le X^{1/2-\varepsilon}\). Section 4 constructs the local
molecules and evaluates their energies. Sections 5--6 control the Gram
matrix and residuals of the molecule family, allowing the vectors to be
used together. The proof then divides into two parts. Sections 7--9
establish the sharp every-centre theorem by eliminating spectrally
distant modes and bounding the number of internal eigenvalues that can
cross a cluster threshold. Short-interval prime counts supply enough
arithmetic labels on either side to determine the rank. Section 10
proves the density-one theorem directly from an ordered mean-square
comparison above a separated complement.

The arithmetic input determines the lower threshold in Theorem 1.1. At
the target width, the relevant prime interval has base
\(x\asymp X^{1-\theta}\) and length \(h\asymp X^\theta\). The
Brun--Titchmarsh upper bound {[}12{]} and the Baker--Harman--Pintz lower
bound \(\pi(x)-\pi(x-x^{21/40})\gg x^{21/40}/\log x\) {[}16{]} give the
two-sided count used in the proof. The strict inequality
\(\theta/(1-\theta)>21/40\) gives \(\theta>21/61\). Using the
Guth--Maynard asymptotic {[}11{]} at exponent \(17/30\) would instead
require \(\theta>17/47\). More generally, a positive-proportion prime
lower bound in intervals of length \(x^{\kappa+\varepsilon}\) gives the
arithmetic condition \(\theta>\kappa/(1+\kappa)\). The cluster count
also requires \(\theta>1/3\), since \(K_B=B^3/X\) must tend to infinity.
The density-one theorem uses global prime estimates and sorting
contraction, which accommodates repeated prime-counting targets.

Cover-matrix spectra of structured product posets were studied by
Anđelić and da Fonseca {[}1{]}. Related divisibility graphs usually
retain every comparable pair or restrict to the divisor lattice of one
integer {[}2,3{]}; the present graph is the cover graph of the radial
truncation \(([1,X],\mid)\). Hub-controlled extreme spectra occur in
sparse random graphs {[}4,5{]}. Alt, Ducatez, and Knowles prove Poisson
statistics and exponential localization at the spectral edge of sparse
Erdős--Rényi graphs {[}6{]}, while Frieze and Tsourakakis obtain a
star-forest decomposition in a random Apollonian model {[}7{]}. The
present result is deterministic and labels a growing family of ordered
modes. Helfgott and Radziwiłł {[}8{]} study a different
prime-divisibility operator with additive moves and a global expansion
objective. The Schur complement, min--max principle, and inertia
arguments used below are standard finite-dimensional tools {[}9,10{]}.

Kline's sparse Redheffer descendant is an arithmetic matrix with
\(O(X)\) nonzero entries. Its determinant represents the Mertens
function, and its two dominant eigenvalues have leading scale
\(\pm\sqrt{\pi(X)}\) with a logarithmic correction {[}13,14{]}. That
operator retains a distinguished Redheffer interaction. The present
paper treats the symmetric zero-diagonal cover adjacency and identifies
a family of order \(X^\theta\) ordered positive eigenvalues.

A companion Lean 4 formalization of Theorem 1.3 and Corollary 1.4 is
registered in Palomar {[}17, version 1{]}. Its scope is described in the
formal-verification section.

\section{The large-prime forest and the small-prime
norm}\label{the-large-prime-forest-and-the-small-prime-norm}

Let \(L_{S,X}\) contain the edges labelled by primes \(p>Y\), and put

\[
 A_{S,X}=L_{S,X}+H_{S,X}.
\tag{2.1}
\]

Figure 1 shows the split for \(X=16\): solid large-prime edges form the
disjoint stars, while dashed small-prime edges comprise the remainder.

\begin{figure}
\centering
\includegraphics[width=0.82\linewidth,height=\textheight,keepaspectratio,alt={The prime-cover graph at X=16, split at Y=4. Solid edges belong to L\_\{S,X\}; dashed edges belong to H\_\{S,X\}.}]{figures/fig-cover-split.pdf}
\caption{The prime-cover graph at \(X=16\), split at \(Y=4\). Solid
edges belong to \(L_{S,X}\); dashed edges belong to \(H_{S,X}\).}
\end{figure}

\subsection{Proposition 2.1 -- exact star
decomposition}\label{proposition-2.1-exact-star-decomposition}

The graph with adjacency \(L_{S,X}\) is a disjoint union of stars. The
nonempty star centred at \(a\le Y\) has degree \(d_{S,X}(a)\), and its
two nonzero normalized eigenvectors are

\[
 u_a^\pm
 =\frac1{\sqrt2}\left(
 \delta_a\pm\frac1{\sqrt{d_{S,X}(a)}}
 \sum_{\substack{p>Y,\ p\notin S\\ap\le X}}\delta_{ap}
 \right),
\tag{2.2}
\]

with eigenvalues \(\pm\mu_a\), where \(\mu_a=\sqrt{d_{S,X}(a)}\).

\textbf{Proof.}

An edge labelled by \(p>Y\) has lower endpoint at most \(Y\) and upper
endpoint above \(Y\). An integer at most \(X\) cannot have two distinct
prime divisors larger than \(Y\). Hence every large-prime leaf has a
unique centre and cannot itself be a centre. The components are stars,
and (2.2) is the standard spectrum of \(K_{1,d}\). \(\square\)

The remaining graph has the sharp norm scale needed throughout the
paper.

\subsection{Proposition 2.2 -- small-prime
norm}\label{proposition-2.2-small-prime-norm}

For fixed \(S\),

\[
 \|H_{S,X}\|\asymp_S\frac{X^{1/4}}{\sqrt{\log X}}.
\tag{2.3}
\]

\textbf{Proof.}

The principal subgraph on the root and the allowed primes at most \(Y\)
is \(K_{1,\pi_S(Y)}\), which gives the lower bound, using the prime
number theorem {[}12{]}. For the upper bound use the positive Schur
weight \(w(n)=n^{-\alpha}\). Uniformly for \(\alpha\) near \(1/2\),
partial summation and Chebyshev's estimate {[}12{]} give

\[
 \sum_{p\le Y}p^{-\alpha}\ll\frac{Y^{1-\alpha}}{\log Y}.
\tag{2.4}
\]

For \(n\le X<(Y+1)^2\), the incoming row sum is
\(\sum_{p\mid n,\,p\le Y}p^\alpha\). Prime divisors at most \(Y^{1/2}\)
contribute \(o(Y^\alpha)\). For \(Y\ge4\), at most four distinct prime
divisors of \(n\) exceed \(Y^{1/2}\): five would have product greater
than \(Y^{5/2}\ge(Y+1)^2>X\). Thus the incoming sum is \(O(Y^\alpha)\).
With

\[
 \alpha=\frac12-\frac{\log\log Y}{2\log Y},
\]

both row contributions are \(O(Y^{1/2}/\sqrt{\log Y})\). The weighted
Schur test proves the upper bound. \(\square\)

We shall repeatedly use, uniformly for \(a\le X^{1/2-\varepsilon}\),

\[
 \mu_a^2\asymp_{S,\varepsilon}
 \frac{X}{a\log(X/a)},
 \qquad
 \|H_{S,X}\|=o_{S,\varepsilon}(\mu_a).
\tag{2.5}
\]

These follow from the prime number theorem and (2.3). In particular, the
min--max principle applied to the positive-star subspace shows that all
indices \(j_S(a)\) used below correspond to positive eigenvalues once
\(X\) is sufficiently large.

\subsection{Proposition 2.3 -- Weyl
baseline}\label{proposition-2.3-weyl-baseline}

Fix a finite set \(S\) of primes and \(0<\theta<1/2\). Uniformly for
allowed centres \(a\le X^\theta\), \[
 \left|\lambda_{j_S(a)}(A_{S,X})^2-\pi_S(X/a)\right|
 \ll_{S,\theta}
 \frac{X^{3/4}}{\sqrt a\,\log X}
 +\frac{X^{1/2}}{\log X}.
\tag{2.6}
\] Consequently the relative estimate (1.11) holds.

\textbf{Proof.}

Since \(a\mapsto d_{S,X}(a)\) is nonincreasing, the positive large-prime
eigenvalue at arithmetic rank \(j_S(a)\) is \(\mu_a\). Weyl's inequality
and the exact identity

\[
 d_{S,X}(a)=\pi_S(X/a)-\pi_S(Y)
\]

give

\[
 \begin{aligned}
 |\lambda_{j_S(a)}(A_{S,X})^2-\pi_S(X/a)|
 &\le \|H_{S,X}\|(2\mu_a+\|H_{S,X}\|)+\pi_S(Y).
 \end{aligned}
\tag{2.7}
\]

Combining (2.3), (2.5), and the PNT proves (2.6). After division by
\(\pi_S(X/a)\), the dominant term is
\(\|H_{S,X}\|/\mu_a\ll_{S,\theta}X^{-(1-2\theta)/4}\); the squared-norm
and boundary terms are \(O_{S,\theta}(X^{-1/2+\theta})\). This proves
(1.11). \(\square\)

\subsection{Proposition 2.4 -- positive-star block
baseline}\label{proposition-2.4-positive-star-block-baseline}

Fix a finite set \(S\) of primes and \(0<\theta<1/2\). Uniformly for
allowed centres \(X^\theta/\log X\le a\le X^\theta\),

\[
 \boxed{
 |\lambda_{j_S(a)}(A_{S,X})^2-\pi_S(X/a)|
 \ll_{S,\theta}\frac{\sqrt X}{\log X}.}
\tag{2.8}
\]

\textbf{Proof.}

Choose a sufficiently large fixed \(C_\star\), put
\(Z=\lceil C_\star a\rceil\), and let \(P_Z\) project onto the positive
large-prime modes with allowed centres \(c\le Z\). All these stars are
active for large \(X\). The compression is
\(P_ZA_{S,X}P_Z=\Lambda_Z+W_Z\), with
\(\Lambda_Z=\operatorname{diag}(\mu_c)\). Unique factorization gives

\[
 (W_Z)_{c,cq}=\frac{1+\sqrt{d_{S,X}(cq)/d_{S,X}(c)}}2\le1
 \qquad(cq\le Z),
\tag{2.9}
\]

for allowed primes \(q\), and every other off-diagonal entry is zero.
The diagonal is zero. Entrywise domination by the prime-cover adjacency
on \(V_S(Z)\), followed by the large/small-prime split at size \(Z\),
therefore gives

\[
 \|W_Z\|\le\|A_{S,Z}\|
 \ll_S\sqrt{\frac Z{\log Z}}
 \ll_{S,\theta}\sqrt{\frac a{\log X}}.
\tag{2.10}
\]

Here nonnegative symmetric matrices satisfy this norm domination by the
Rayleigh principle applied to coordinatewise absolute values. The bound
on \(A_{S,Z}\) uses \(\|L_{S,Z}\|\le\sqrt{\pi_S(Z)}\), Proposition 2.2
at size \(Z\), and the PNT; it uses no molecule estimate.

Let \(\tau_j\) be the ordered eigenvalues of \(\Lambda_Z+W_Z\).
Monotonicity of the star degrees and Weyl give
\(|\tau_{j_S(a)}-\mu_a|\le\|W_Z\|=o(\mu_a)\). On \(P_Z^\perp\), the
forest has positive top at most \(\mu_b\), where \(b\) is the first
allowed centre above \(Z\); all other sectors are nonpositive. Uniform
PNT gives \(\mu_b^2/\mu_a^2\le C_\star^{-1}+o(1)\). Consequently the
full adjacency complement has top below \(\tau_{j_S(a)}-c\mu_a\), after
increasing \(C_\star\), since \(\|H_{S,X}\|=o(\mu_a)\). Its coupling to
\(P_Z\) has norm at most \(\|H_{S,X}\|\).

The finite-dimensional Schur comparison in Lemma 5.2 now yields

\[
 |\lambda_{j_S(a)}(A_{S,X})-\mu_a|
 \le\|W_Z\|+O_{S,\theta}(\|H_{S,X}\|^2/\mu_a)
 \ll_{S,\theta}\sqrt{\frac a{\log X}}.
\tag{2.11}
\]

Squaring costs \(O_{S,\theta}(\sqrt X/\log X+a/\log X)\). Finally
\(\mu_a^2=\pi_S(X/a)-\pi_S(Y)\) and \(\pi_S(Y)\ll_S\sqrt X/\log X\),
proving (2.8). \(\square\)

\section{The exact one-exit
compression}\label{the-exact-one-exit-compression}

Let \(P=P_+\) be the orthogonal projection onto the span of all positive
star modes \(u_a^+\), and put \(Q=I-P\). Define

\[
 C_0=QL_{S,X}Q,
 \qquad
 K=QH_{S,X}P.
\tag{3.1}
\]

Let \(\mathcal E\) be the smallest reducing subspace of the self-adjoint
operator \(C_0\) containing \({\rm ran}\,K\). The one-exit space and its
compressed adjacency are

\[
 \mathcal R=P\ell^2(V_S(X))\oplus\mathcal E,
 \qquad
 G_{S,X}=P_{\mathcal R}A_{S,X}|_{\mathcal R}.
\tag{3.2}
\]

This space keeps every positive star mode and exactly the nonpositive
large-prime spectral components reached in one small-prime step. It is a
proper compression of the full graph: most mean-zero leaf modes of a
large star are not charged by \(K\).

We first record the linear-algebra comparison that transfers results for
\(G_{S,X}\) back to \(A_{S,X}\).

\subsection{Lemma 3.1 -- two-stage Schur
comparison}\label{lemma-3.1-two-stage-schur-comparison}

Let

\[
 \mathcal A=
 \begin{pmatrix}T&K^*&0\\K&D&R^*\\0&R&C\end{pmatrix},
 \qquad
 \mathcal G=\begin{pmatrix}T&K^*\\K&D\end{pmatrix}
\tag{3.3}
\]

be Hermitian, and suppose

\[
 \lambda_{\max}(D),\lambda_{\max}(C),\|K\|,\|R\|\le B.
\]

If the \(j\)-th eigenvalue \(\rho_j\) of \(\mathcal G\) satisfies
\(\rho_j\ge4B\), then

\[
 0\le\lambda_j(\mathcal A)^2-\rho_j^2
 \le 7\frac{B^4}{\rho_j^2}.
\tag{3.4}
\]

\textbf{Proof.}

Interlacing gives the lower bound. Put

\[
 \delta=3B^4/\rho_j^3,
 \qquad z=\rho_j+\delta,
 \qquad s=B^2/(z-B).
\]

Eliminating the last block at energy \(z\) adds to the \(D\)-block a
positive operator bounded above by \(sI\). Eliminate the \(D\)-block in
this upper comparison and compare it with the Schur form of
\(\mathcal G-\rho_j\). If \(s\le\delta\), the change of self-energy is
nonpositive. If \(s>\delta\), the resolvent identity gives

\[
 \left\|K^*\bigl((z-s-D)^{-1}-(\rho_j-D)^{-1}\bigr)K\right\|
 \le\frac{8B^4}{3\rho_j^3}<\delta.
\]

Sylvester inertia therefore shows that \(\mathcal A\) has at most
\(j-1\) eigenvalues above \(z\), so
\(0\le\lambda_j(\mathcal A)-\rho_j\le\delta\). Since \(\rho_j\ge4B\),
squaring gives (3.4). \(\square\)

\subsection{Theorem 3.2 -- transfer from one exit to the full
graph}\label{theorem-3.2-transfer-from-one-exit-to-the-full-graph}

Let \(\rho_1\ge\rho_2\ge\cdots>0\) be the positive eigenvalues of
\(G_{S,X}\). For fixed \(\varepsilon>0\), uniformly whenever
\(a_j\le X^{1/2-\varepsilon}\),

\[
 \boxed{
 0\le\lambda_j(A_{S,X})^2-\rho_j^2
 \ll_{S,\varepsilon}
 \frac{a_j\log(X/a_j)}{(\log X)^2}
 \ll_{S,\varepsilon}\frac{a_j}{\log X}.}
\tag{3.5}
\]

\textbf{Proof.}

With \(\mathcal F=Q\ell^2\ominus\mathcal E\), the decomposition
\(P\oplus\mathcal E\oplus\mathcal F\) has the form (3.3). The
\(P\)-to-\(\mathcal F\) block vanishes by the definition of
\(\mathcal E\), and all remaining off-diagonal blocks have norm at most
\(B_X=\|H_{S,X}\|\). The \(D\)- and \(C\)-blocks have top eigenvalue at
most \(B_X\), since \(C_0\le0\).

Interlacing with the positive-star compression gives
\(\rho_j\ge\mu_{a_j}-B_X\). Equations (2.3)--(2.5) imply
\(\rho_j\ge4B_X\) uniformly in the stated range. Lemma 3.1 yields

\[
 \lambda_j^2-\rho_j^2
 \ll\frac{B_X^4}{\mu_{a_j}^2}
 \ll_{S,\varepsilon}
 \frac{a_j\log(X/a_j)}{(\log X)^2},
\]

which is (3.5). \(\square\)

\subsection{Corollary 3.3 -- uniform relative one-exit
comparison}\label{corollary-3.3-uniform-relative-one-exit-comparison}

Fix \(\varepsilon>0\). Uniformly over the indices whose arithmetic
centres satisfy \(a_j\le X^{1/2-\varepsilon}\),

\[
 \boxed{
 \sup_{a_j\le X^{1/2-\varepsilon}}
 \frac{\left|\lambda_j(A_{S,X})^2-\rho_j(G_{S,X})^2\right|}
 {\pi_S(X/a_j)}\longrightarrow0.}
\tag{3.6}
\]

In particular, (3.6) holds simultaneously for every \(a_j\le X^\theta\)
when \(\theta<1/2\) is fixed.

\textbf{Proof.}

Theorem 3.2 and the prime number theorem give, uniformly in the stated
range,

\[
 \frac{\left|\lambda_j^2-\rho_j^2\right|}{\pi_S(X/a_j)}
 \ll_S
 \frac{a_j^2\log^2(X/a_j)}{X(\log X)^2}
 \ll_{S,\varepsilon}X^{-2\varepsilon}=o(1).
\]

This proves (3.6). \(\square\)

\section{The first-exit correction and principal
molecules}\label{the-first-exit-correction-and-principal-molecules}

Fix an active centre \(a\). Put \(u=u_a^+\), \(\mu=\mu_a\),

\[
 h_a=P H_{S,X}u,
 \qquad
 k_a=Q H_{S,X}u.
\tag{4.1}
\]

Every component of \(h_a\oplus k_a\) lies in a large-prime star reached
from the \(a\)-star by multiplying or dividing the centre by one allowed
small prime. Distinct targets are orthogonal. If \(q\le Y\) is an
allowed prime, the up-target is \(aq\); if \(q\mid a\), the down-target
is \(a/q\).

\begin{figure}
\centering
\includegraphics[width=0.7\linewidth,height=\textheight,keepaspectratio,alt={The two first-exit families from the star at a. Multiplication by q reaches the up-star at aq; division by a prime q\textbackslash mid a reaches the down-star at a/q.}]{figures/fig-first-exit.pdf}
\caption{The two first-exit families from the star at \(a\).
Multiplication by \(q\) reaches the up-star at \(aq\); division by a
prime \(q\mid a\) reaches the down-star at \(a/q\).}
\end{figure}

\subsection{Lemma 4.1 -- exact local
self-energy}\label{lemma-4.1-exact-local-self-energy}

Let \(D_+\) be the restriction of the positive-star energy operator to
the target modes reached from the \(a\)-star, excluding \(u_a^+\). The
vector \(h_a\) belongs to this target space. All inverses involving
\(\mu-D_+\) below are taken on that space, not on the full positive
sector, where \(\mu\) is an eigenvalue. Retain \(C_0\) on the
nonpositive sector. For the sub-square-root ranges used below the target
energies are separated from \(\mu\), and

\[
 \boxed{
 2\mu\left(
 \langle h_a,(\mu-D_+)^{-1}h_a\rangle
 +\langle k_a,(\mu-C_0)^{-1}k_a\rangle
 \right)-\pi_S(Y)
 =M_{S,a,X}.}
\tag{4.2}
\]

\textbf{Proof.}

For an active up-target put \(r=d_{S,X}(aq)/d_{S,X}(a)\). Its positive
and negative coefficients are

\[
 \frac{1+\sqrt r}{2},
 \qquad
 \frac{1-\sqrt r}{2},
\]

at energies \(+\mu\sqrt r\) and \(-\mu\sqrt r\). Their contribution to
twice the normalized self-energy is

\[
 \frac{(1+\sqrt r)^2}{2(1-\sqrt r)}
 +\frac{(1-\sqrt r)^2}{2(1+\sqrt r)}
 =1+\frac{4r}{1-r}.
\tag{4.3}
\]

An inactive up-target contributes \(1\). Summing these leading terms
gives \(\pi_S(Y)\).

For a down-target \(c=a/q\), put \(s=d_{S,X}(c)/d_{S,X}(a)>1\). The
positive, negative, and mean-zero leaf components on the \(c\)-star give

\[
 \frac{5-s}{1-s}.
\tag{4.4}
\]

This follows by inverting
\(\mu\begin{smallmatrix}1&-\sqrt s\\-\sqrt s&1\end{smallmatrix}\) on the
centre--constant-leaf plane and adding the kernel mass
\((s-1)/(2s\mu)\). Unique factorization makes the target spaces
orthogonal, so (4.3)--(4.4) add to (4.2). \(\square\)

Let \(\mathcal B_a\) be the coordinate space of the entire boundary star
at \(a\), including both modes \(u_a^\pm\) and its mean-zero leaf
kernel. Let \(\mathcal U_a\) be the orthogonal sum of the entire target
stars at \(aq\), for allowed primes \(q\le Y\), and at \(a/q\), for
prime divisors \(q\mid a\). An inactive up-target is the singleton
\(\{aq\}\), not an omitted coordinate. On a fixed sub-square-root range
all these singleton vertices are at most \(X\). Put
\(K_a=P_{\mathcal U_a}H_{S,X}|_{\mathcal B_a}\). The raw principal
molecule is

\[
 \mathcal M_a=
 \begin{pmatrix}
  L_{S,X}|_{\mathcal B_a}&K_a^*\\
  K_a&L_{S,X}|_{\mathcal U_a}
 \end{pmatrix}
\tag{4.5}
\]

on \(\mathcal B_a\oplus\mathcal U_a\). This is a principal submatrix of
\(A_{S,X}\). Indeed, small-prime edges preserve the retained large-prime
factor and reverse the parity of the remaining number of prime factors;
all first-exit targets have the same such parity, so no small-prime edge
joins two of them. The stars themselves are disjoint.

Let \(\nu_a>0\) be the eigenvalue continuing \(\mu_a\), and extend its
unit eigenvector \(\widetilde f_a\) by zero to the full graph, with
\(\langle u_a^+,\widetilde f_a\rangle>0\). Write its boundary part as
\(\alpha_a^+u_a^++\alpha_a^-u_a^-+\zeta_a\), where
\(\zeta_a\in\ker L_{S,X}|_{\mathcal B_a}\). The full boundary, rather
than only \(u_a^+\), is needed for the cancellation below. An uncharged
zero-mode component may lie outside \(\mathcal R\). We therefore use the
projected, normalized vector

\[
 z_a=(I-P_{\mathcal R})\widetilde f_a,
 \qquad
 f_a=\frac{P_{\mathcal R}\widetilde f_a}
 {\|P_{\mathcal R}\widetilde f_a\|},
 \qquad
 g_a=G_{S,X}f_a-\nu_af_a.
\tag{4.6}
\]

Put

\[
 F_{S,a,X}=\pi_S(X/a)+M_{S,a,X}.
\tag{4.7}
\]

\subsection{Proposition 4.2 -- molecule energy, projection, and
residual}\label{proposition-4.2-molecule-energy-projection-and-residual}

Fix \(0<\vartheta<1/2\). Uniformly for allowed \(a\le X^\vartheta\),

\[
 \nu_a^2=F_{S,a,X}+e_{a,X},
\tag{4.8}
\]

where

\[
 |e_{a,X}|
 \ll_{S,\vartheta}
 (\log\log X+\omega(a))\frac a{\sqrt X}
 +\frac{\log X}{\sqrt X}.
\tag{4.9}
\]

The discarded projection satisfies

\[
 \begin{aligned}
 \|f_a-u_a^+\|^2&\ll_{S,\vartheta}\frac a{\sqrt X},
 &L_{S,X}z_a&=0,\\
 \|z_a\|^2&\ll_{S,\vartheta}
 \frac{a(\log X)^2}{X^{3/2}}
 +\frac{a^3\omega(a)\log X}{X^2},\\
 \|A_{S,X}z_a\|^2&\ll_{S,\vartheta}
 \frac{a\log X}{X}+\frac{a^3\omega(a)}{X^{3/2}}.
 \end{aligned}
\tag{4.10}
\]

Apart from the projection term in (4.10), \(g_a\) comes only from
small-prime edges from a target space to the next unretained layer.
Moreover, for every fixed \(C_\star\), every \(B\le X^\vartheta\), and
some fixed exponent \(C_S\),

\[
 \sum_{a\le C_\star B}\|g_a\|^2\ll_{S,\vartheta}B(\log X)^{C_S}.
\tag{4.11}
\]

\textbf{Proof.}

All active up-target ratios are at most \(1/2+o(1)\), and all
down-target ratios are at least \(2+o(1)\); the latter follows from the
fixed-ratio argument in (9.7b). Thus the diagonal forest in (4.5) has a
simple eigenvalue \(\mu_a\) separated from its other eigenvalues by a
fixed multiple of \(\mu_a\). Since \(\|K_a\|\le\|H_{S,X}\|=o(\mu_a)\),
Weyl's inequality gives a unique molecule eigenvalue in a fixed
neighborhood of \(\mu_a\).

Eliminating the target stars gives the exact boundary equation

\[
 \bigl(\nu_a-L_{\mathcal B_a}-\Sigma_a(\nu_a)\bigr)v_a=0,
 \qquad
 \Sigma_a(\lambda)=K_a^*(\lambda-L_{\mathcal U_a})^{-1}K_a,
 \quad v_a=P_{\mathcal B_a}\widetilde f_a.
\tag{4.12}
\]

First compress this equation to \(\operatorname{span}\{u_a^+,u_a^-\}\);
the boundary-kernel contribution will be bounded below. Write
\(z=\lambda/\mu_a\), \(P=\pi_S(Y)\), and \(d=\mu_a^2\). Let
\(\mathbf F(z)\) have entries
\(\mu_a\langle K_au_a^\sigma,(z\mu_a-L_{\mathcal U_a})^{-1}
K_au_a^\tau\rangle\). The two-mode equation is
\(\det(\operatorname{diag}(z-1,z+1)-\mathbf F(z)/d)=0\). For an
up-target of ratio \(r\), its deviation from
\((2z)^{-1}\begin{pmatrix}1&1\\1&1\end{pmatrix}\) is

\[
 \mathbf R_r(z)=
 \frac{r}{2z(z^2-r)}
 \begin{pmatrix}
  (z+1)^2&-(z^2-1)\\
  -(z^2-1)&(z-1)^2
 \end{pmatrix}.
\tag{4.13}
\]

After the boundary self-energy is divided by \(d\) in the dimensionless
two-mode determinant, the universal terms sum to
\(\gamma(z)\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\), where
\(\gamma(z)=P/(2zd)\), and the corresponding determinant is exactly

\[
 (z-1-\gamma)(z+1-\gamma)-\gamma^2
 =z^2-1-P/d.
\tag{4.14}
\]

Thus no pure \(P^2/d^2\) term remains. The matrices (4.13), their first
derivatives, and the analogous down-target rational functions have total
norm \(O_{S,\vartheta}(\log\log X+\omega(a))\) on a fixed neighborhood
of \(z=1\); all denominators there are separated from zero. The first
local identities also give

\[
 2R_{++}(1)=M_{S,a,X},
 \qquad
 R_{+-}(1)=-\omega(a)/2.
\]

Let \(\nu_a^{(2)}\) denote the positive root of this two-mode equation.
Expanding its determinant at the unique positive root of (4.14), the
pure \(P\)-terms cancel and every remaining term contains at least one
\(R_{\sigma\tau}\)-factor. The mean-value theorem and the preceding
derivative bounds therefore give

\[
 |z-1|\ll_{S,\vartheta}\frac a{\sqrt X},
 \qquad
 |(\nu_a^{(2)})^2-F_{S,a,X}|
 \ll_{S,\vartheta}
 (\log\log X+\omega(a))\frac a{\sqrt X}
 +\frac{\log X}{\sqrt X}.
\]

This proves (4.8)--(4.9) for the two-mode compression, apart from the
boundary-kernel response estimated below. The cancellation between the
positive and negative entries of an up-star is essential; estimating
them separately would leave a spurious quadratic boundary term.

Before treating the uncharged kernel, the direct-sum target resolvent
gives

\[
 \|\widetilde f_a-u_a^+\|^2
 \ll_{S,\vartheta}
 \frac{\pi_S(Y)+\omega(a)}{\mu_a^2}
 +O_{S,\vartheta}\!\left(\frac{a^2}{X}\right)
 \ll_{S,\vartheta}\frac a{\sqrt X}.
\]

Projection and normalization change this by the smaller quantity
estimated below, proving the first assertion of (4.10).

We first bound the boundary kernel \(\zeta_a\), separately from the
projection \(z_a\). For a boundary leaf \(ap\), put

\[
 n_a(p)=\#\{q\le Y:q\notin S,\ q\text{ prime},\ apq\le X\}.
\]

Let \(Q_0\) project onto the boundary leaf kernel, and define
\(c_{a,\pm}=Q_0\Sigma_a(z\mu_a)u_a^\pm\). Put \[
 H_a(p;z)=
 \sum_{\substack{q\le Y,\ q\notin S\\q\ {\rm prime},\ apq\le X}}
       \frac1{z^2-r_{q,X}(a)},\qquad
 \overline H_a(z)=\frac1{d_a}\sum_{Y<p\le X/a}H_a(p;z),
\] where all leaf sums omit primes in \(S\). The explicit up-star
inverse gives the exact leaf values \[
 c_{a,+}(ap)=\frac{z+1}{\sqrt2\,d_a}
       \bigl(H_a(p;z)-\overline H_a(z)\bigr),\qquad
 c_{a,-}=\frac{1-z}{1+z}\,c_{a,+}.
\] The down-target values are constant on all boundary leaves and
disappear under \(Q_0\). Each summand in \(H_a(p;z)\) is uniformly
bounded, so subtracting its mean and using \(|H_a(p;z)|\ll n_a(p)\)
gives

\[
 \|c_{a,+}\|^2+\|c_{a,-}\|^2
 \ll_{S,\vartheta}
 \frac1{\mu_a^2d_{S,X}(a)}
 \sum_{Y<p\le X/a}n_a(p)^2.
\tag{4.15}
\]

Chebyshev's estimate, after splitting \(p\) into dyadic intervals, gives

\[
 \sum_{Y<p\le X/a}n_a(p)^2
 \ll_{S,\vartheta}
 \frac{XY}{a^2\log X\,\log^2(2Y/a)}.
\tag{4.16}
\]

Indeed on \(p\asymp P\) one has \(n_a(p)\ll X/(aP\log(2X/(aP)))\), while
the interval contains \(O(P/\log P)\) primes. Put \(R=X/(aY)\) and
\(P\asymp2^jY\). The remaining dyadic sum is bounded by
\(\sum_{2^j\le R}2^{-j}/\log^2(2R/2^j)\ll1/\log^2(2R)\). For
\(2^j\le\sqrt R\) use the lower bound \(\tfrac12\log R\) for the
logarithm; the other terms sum to \(O(R^{-1/2})\), which is smaller.
Since \(\mu_a^2=d_{S,X}(a)\asymp X/(a\log(X/a))\), (4.15)--(4.16) imply

\[
 \|c_{a,+}\|^2+\|c_{a,-}\|^2
 \ll_{S,\vartheta}\frac{\log X}{\sqrt X}.
\tag{4.17}
\]

On the root window,
\(\|Q_0\Sigma_a(\lambda)Q_0\|\ll\|H_{S,X}\|^2/\mu_a=o(\mu_a)\). The
kernel block is therefore separated from \(\nu_a\) by \(\gg\mu_a\). Its
Schur contribution to the two-mode equation has norm
\(O((\|c_{a,+}\|^2+\|c_{a,-}\|^2)/\mu_a)\), with the same bound for its
dimensionless derivative. Consequently

\[
 |\nu_a^2-(\nu_a^{(2)})^2|\ll_{S,\vartheta}\frac{\log X}{\sqrt X},
 \qquad
 \|\zeta_a\|^2\ll_{S,\vartheta}
 \frac{a(\log X)^2}{X^{3/2}},
 \qquad |\alpha_a^-|\ll_{S,\vartheta}\frac a{\sqrt X}.
\tag{4.17a}
\]

The first estimate follows by the mean-value theorem for the simple
two-mode root; the second follows from the boundary-kernel equation; the
third follows from the negative-mode row, whose diagonal gap is
\(2\mu_a+o(\mu_a)\). This proves the full-molecule energy estimate. The
kernel-driven target response has norm
\(O(\|H_{S,X}\|\|\zeta_a\|/\mu_a)=o(\|\zeta_a\|)\).

We next locate the discarded projection. If \(\ell\) is the smallest
prime outside \(S\), the negative \(a\)-mode occurs with nonzero
coefficient in \(QH_{S,X}u_{\ell a}^+\). Every other down-target there
has centre at most \(\ell a/(\ell+1)\), and every up-target has centre
at least \(\ell^2a\). Uniform PNT separates their degrees from \(d_a\).
The spectral projection of \(C_0\) at \(-\mu_a\) therefore shows
\(u_a^-\in\mathcal E\). Here \(\ell a\le Y\) for all large \(X\).

On the negative target modes, the responses to \(u_a^-\) and to
\(\zeta_a\) are functions of the target degree times the corresponding
spectral components of \(QH_{S,X}u_a^+\). To check equal-degree targets,
note that two up-stars of the same degree use the identical initial
segment of boundary primes, so their partial sums of \(\zeta_a(ap)\)
agree. Down-targets use the whole boundary segment, whose kernel sum is
zero. Up- and down-target degrees lie on opposite sides of \(d_a\). Thus
all negative target components belong to \(\mathcal E\). Only zero modes
can be discarded, proving \(L_{S,X}z_a=0\).

There is a second zero-mode source besides \(\zeta_a\). Write the
zero-mode part of \(H_{S,X}u_a^+\) as \(C_a+D_a\), where \(C_a\) is the
inactive up-target part and \(D_a\) is the down-target leaf-kernel part.
For \(H_{S,X}u_a^-\) the corresponding part is \(C_a-D_a\), and
\(\|D_a\|^2\le\omega(a)/2\). Since \(C_a+D_a\in\mathcal E\), the
uncharged signed response is exactly
\(-2\alpha_a^-\nu_a^{-1}(I-P_{\mathcal R})D_a\). Together with the
kernel-driven response, this gives

\[
 \|z_a\|^2\ll_{S,\vartheta}
 \|\zeta_a\|^2+
 \frac{|\alpha_a^-|^2\omega(a)}{\nu_a^2}
 \ll_{S,\vartheta}
 \frac{a(\log X)^2}{X^{3/2}}
 +\frac{a^3\omega(a)\log X}{X^2}.
\]

Since \(A_{S,X}z_a=H_{S,X}z_a\), Proposition 2.2 proves the last
estimate in (4.10).

For the residual, write \(\widetilde f_a=s_a+i_a+k_a^{\rm ker}\), where
\(s_a=\alpha_a^+u_a^++\alpha_a^-u_a^-\),
\(i_a=(\nu_a-L_{\mathcal U_a})^{-1}K_as_a\), and
\(k_a^{\rm ker}=\zeta_a+(\nu_a-L_{\mathcal U_a})^{-1}K_a\zeta_a\). Let
\(P_a\) be the coordinate projection onto the whole principal molecule.
Its raw residual is exactly
\((I-P_a)H_{S,X}(i_a+k_a^{\rm ker}-\zeta_a)\): every return to the
entire boundary star is removed before taking a norm.

Write \(s_a=\beta_0\delta_a+\beta_1\psi_a\), with
\(|\beta_0|+|\beta_1|=O(1)\), and put \(z=\nu_a/\mu_a\), \(d=d_a\). On
any target star of degree \(D\), a source \((b_0,(b_p)_p)\) has the
exact resolvent values

\[
 v(c)=\frac{\nu_a b_0+\sum_p b_p}{\nu_a^2-D},
 \qquad v(cp)=\frac{b_p+v(c)}{\nu_a}.
\tag{4.17b}
\]

For an up-target this gives \(v(aq)=(z\beta_0+r\beta_1)/(\mu_a(z^2-r))\)
and \(v(aqp)=(\beta_0+z\beta_1)/(d(z^2-r))\). For a down-target,
\(s=d_{a/q}/d\gg_{S,\vartheta}q\) and
\(v(a/q)=(z\beta_0+\beta_1)/(\mu_a(z^2-s))\). Thus the required absolute
majorants are

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Target coordinate & Range & Coefficient bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Up centre \(aq\) & \(q\le Y\) & \(C/\mu_a\) \\
Down centre \(a/q\) & \(q\mid a\) & \(C/(q\mu_a)\) \\
Up leaf \(aqp\) & \(aqp\le X\) & \(C/d_a\) \\
Down leaf \((a/q)p\) & \(ap\le X\) & \(C/d_a\) \\
Down leaf \((a/q)p\) & \(X/a<p\le Xq/a\) & \(C/(q d_a)\) \\
\end{longtable}
}

After one further small-prime edge and deletion of boundary returns, a
reduced base quotient is \(qr\), \(q/r\) with \(q\ne r\), or \(1/(qr)\).
The two down-primes must divide the source in their stated order. Each
quotient has at most two step orderings; a retained prime \(p>Y\) is
unique. These facts bound multiplicity before squaring.

Put \(\mathcal P_Y=1+\sum_{q\le Y}q^{-1}\). Chebyshev summation gives \[
 \#\{q,r\text{ prime}:qr\le T\}
 \ll \frac{T\log\log(3T)}{\log(2T)}.
\] For leaf labels sum over the retained prime first; its logarithm is
\(\asymp\log X\). The coefficient table yields

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Residual family
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Squared-mass bound, up to a fixed power of \(1+\omega(a)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Centre, two up-steps & \(C\mathcal P_Y\) \\
Centre, mixed or two down-steps & \(C(\pi_S(Y)+1)/d_a\) \\
Leaf, two up-steps & \(C\mathcal P_Y^2/d_a\) \\
Leaf, mixed or two down-steps & \(C(1+a)\mathcal P_Y/d_a\) \\
\end{longtable}
}

For the last row, an inner down-leaf segment has at most
\(O(d_a q\mathcal P_Y)\) subsequent prime pairs and coefficient
\(O(d_a^{-1})\); use \(q\le a\). On the outer segment the same count is
multiplied by \(q^{-2}\), retaining the down-star weight. For two
up-steps the leaf count is at most \(O(d_a\mathcal P_Y^2)\). All four
rows are polylogarithmic uniformly on \(a\le X^\vartheta\), because
\(\pi_S(Y)/d_a\ll a/\sqrt X\) and \(a/d_a\ll a^2\log X/X=o(1)\). The
signed raw residual therefore has squared norm \(O((\log X)^C)\). The
kernel-driven residual has squared norm at most
\(C\|H_{S,X}\|^4\|\zeta_a\|^2/\mu_a^2\), which is smaller.

Projection contributes \(P_{\mathcal R}H_{S,X}z_a\), followed by the
bounded normalization in (4.6). Summing its squared norm gives

\[
 \sum_{a\le C_\star B}\|P_{\mathcal R}H_{S,X}z_a\|^2
 \le \|H_{S,X}\|^2
      \sum_{a\le C_\star B}\|z_a\|^2
 \ll_{S,\vartheta}
 \frac{B^2L}{X}+\frac{B^4L^C}{X^{3/2}}
 \ll_{S,\vartheta}B L^C.
\]

Here \(L=\log X\), and the fixed exponent absorbs the bounded word
multiplicities. The raw-residual bound and this projection estimate
prove (4.11). \(\square\)

\subsection{Lemma 4.3 -- size of the first-exit
correction}\label{lemma-4.3-size-of-the-first-exit-correction}

For every fixed \(S\) and \(0<\vartheta<1/2\), uniformly for allowed
\(a\le X^\vartheta\),

\[
 |M_{S,a,X}|\ll_{S,\vartheta}\log X.
\tag{4.18}
\]

\textbf{Proof.}

Uniform PNT bounds on this sub-square-root range give
\(r_{q,X}(a)\ll_{S,\vartheta}q^{-1}\), with all nonzero up-ratios
bounded away from one. Thus the up-sum is \(O_S(\log\log X)\). They also
give \(s_{q,X}(a)\ge1+c_{S,\vartheta}\) for every prime divisor
\(q\mid a\), so every down summand is \(O_{S,\vartheta}(1)\). The
down-sum is \(O_{S,\vartheta}(\omega(a))=O(\log X)\). \(\square\)

\section{Finite-dimensional tools}\label{finite-dimensional-tools}

We now pass from individual molecules to their combined span. The
following lemmas control reorthonormalization, the complementary
spectrum, and ordered eigenvalue errors. Section 6 applies them to the
molecule family.

\subsection{Lemma 5.1 -- frame
commutator}\label{lemma-5.1-frame-commutator}

Let \(T=T^*\), let \(V\) have full column rank, and suppose

\[
 TV=VD+J,\qquad D=D^*,\qquad \Gamma=V^*V.
\tag{5.1}
\]

Then

\[
 D\Gamma-\Gamma D=V^*J-J^*V.
\tag{5.2}
\]

If \(\|\Gamma-I\|\le1/2\), put

\[
 Q=V\Gamma^{-1/2},\qquad E=TQ-QD.
\tag{5.3}
\]

For either the operator norm or the Hilbert--Schmidt norm, denoted by
\(\|\cdot\|_*\),

\[
 \|E\|_*\ll\|J\|_*.
\tag{5.4}
\]

Moreover, with

\[
 M=Q^*TQ,\qquad R=(I-QQ^*)TQ,
\]

one has

\[
 \|M-D\|_*\le\|E\|_*,
 \qquad
 \|R\|_*\le\|E\|_*,
 \qquad *\in\{2,\infty\}.
\tag{5.5}
\]

\textbf{Proof.}

Self-adjointness gives

\[
 V^*TV=\Gamma D+V^*J=D\Gamma+J^*V,
\]

which proves (5.2). On \([1/2,3/2]\), the divided difference of
\(x\mapsto x^{-1/2}\) is bounded. The integral formula for negative
fractional powers (equivalently, the divided-difference formula in an
eigenbasis of \(\Gamma\)) gives, for \(*\in\{2,\infty\}\),

\[
 \|[D,\Gamma^{-1/2}]\|_*
 \ll\|[D,\Gamma]\|_*
 \ll\|J\|_*.
\]

Since

\[
 E=V[D,\Gamma^{-1/2}]+J\Gamma^{-1/2},
\]

the frame bounds prove (5.4). Finally, \(M-D=Q^*E\) and \(R=(I-QQ^*)E\).
\(\square\)

\textbf{Hilbert--Schmidt refinement.} Under the same hypotheses, write
\(\operatorname{sym}B=(B+B^*)/2\). Then

\[
 \boxed{
 \|M-D-\operatorname{sym}(V^*J)\|_{\rm HS}
 \ll\|\Gamma-I\|\,\|J\|_{\rm HS}.}
\tag{5.5a}
\]

Indeed, self-adjointness gives
\(V^*TV=(\Gamma D+D\Gamma)/2+\operatorname{sym}(V^*J)\). Conjugating the
symmetrized residual by \(\Gamma^{-1/2}\) changes it in Hilbert--Schmidt
norm by at most \(O(\|\Gamma-I\|\,\|J\|_{\rm HS})\). In an eigenbasis of
\(\Gamma\), the remaining difference from \(D\) has entries

\[
 \frac{(\sqrt{\gamma_i}-\sqrt{\gamma_j})^2}
 {2\sqrt{\gamma_i\gamma_j}}D_{ij}.
\]

They vanish when \(\gamma_i=\gamma_j\). Otherwise divide their
coefficient by \(\gamma_j-\gamma_i\); the resulting multiplier is
\(O(\|\Gamma-I\|)\), uniformly for \(\gamma_i,\gamma_j\in[1/2,3/2]\).
Equation (5.2) and \(\|V\|\le\sqrt{3/2}\) give (5.5a).

In particular, under the global estimates (6.3) and (6.4), the squared
cost of this Gram correction is bounded by

\[
 (\log X)^C\left(\frac{B^2}{X}+\frac{B^5}{X^2}\right)
 =o\!\left(\frac{B^3}{X\log X}\right)
\tag{5.5b}
\]

on a fixed positive sub-square-root power band. This is a bound for the
complete matrix before taking its local compression. The matrix that
remains to be estimated is \(\operatorname{sym}(V^*J)\), whose entries
involve the complete output vectors; coefficients of \(U^*J\) for an
auxiliary star-mode frame \(U\) are not interchangeable with them.

\subsection{Lemma 5.2 -- ordered eigenvalues above a separated
complement}\label{lemma-5.2-ordered-eigenvalues-above-a-separated-complement}

Let

\[
 T=\begin{pmatrix}M&R^*\\R&C\end{pmatrix}=T^*
\]

on \(\mathbb C^m\oplus\mathcal K\), and let \(\tau_1\ge\cdots\ge\tau_m\)
be the eigenvalues of \(M\). If

\[
 \sup\sigma(C)\le\beta<\tau_k,
\]

then

\[
 \boxed{
  0\le\lambda_k(T)-\tau_k
  \le \frac{\|R\|^2}{\tau_k-\beta}.}
\tag{5.6}
\]

\textbf{Proof.}

Compression interlacing gives \(\lambda_k(T)\ge\tau_k\). Put

\[
 \delta=\frac{\|R\|^2}{\tau_k-\beta},
 \qquad t=\tau_k+\delta.
\]

The complement block \(C-tI\) is negative definite. Sylvester inertia
and Schur elimination give

\[
 \#\{j:\lambda_j(T)>t\}
 =n_+\!\left(M-tI+R^*(t-C)^{-1}R\right).
\]

Since

\[
 0\le R^*(t-C)^{-1}R
 \le \frac{\|R\|^2}{t-\beta}I
 \le\delta I,
\]

the Schur form is bounded above by \(M-\tau_kI\), which has at most
\(k-1\) positive eigenvalues. Hence \(\lambda_k(T)\le t\), proving
(5.6). \(\square\)

\subsection{Lemma 5.3 -- complement of an energy-weighted
graph}\label{lemma-5.3-complement-of-an-energy-weighted-graph}

Let \(L=L^*\) reduce \(\mathcal P\oplus\mathcal P^\perp\), suppose
\(L|_{\mathcal P}=\Lambda\ge0\), and write
\(\beta=\sup\sigma(L|_{\mathcal P^\perp})\ge0\). Let
\(\mathcal Q=\{p+Tp:p\in\mathcal P\}\) be the graph of
\(T:\mathcal P\to\mathcal P^\perp\). For every self-adjoint \(H\), the
compression \(C=P_{\mathcal Q^\perp}(L+H)|_{\mathcal Q^\perp}\)
satisfies

\[
 \boxed{\sup\sigma(C)\le
 \beta+\|T\Lambda^{1/2}\|^2+\|H\|.}
\tag{5.7}
\]

\textbf{Proof.}

Every \(x\in\mathcal Q^\perp\) has the unique form \(x=-T^*y+y\), with
\(y\in\mathcal P^\perp\). The two summands are orthogonal, so
\(\|y\|\le\|x\|\), and the reducing decomposition gives

\[
 \langle x,Lx\rangle
 =\langle y,L|_{\mathcal P^\perp}y\rangle
  +\langle T^*y,\Lambda T^*y\rangle
 \le(\beta+\|T\Lambda^{1/2}\|^2)\|y\|^2.
\]

For unit \(x\), add \(|\langle x,Hx\rangle|\le\|H\|\). The coefficient
\(\beta+\|T\Lambda^{1/2}\|^2\) is nonnegative, so replacing \(\|y\|^2\)
by \(\|x\|^2=1\) preserves the upper bound. The variational principle
proves (5.7). \(\square\)

\subsection{Lemma 5.4 -- ordered residual
comparison}\label{lemma-5.4-ordered-residual-comparison}

Let \(T=T^*\) on a finite-dimensional Hilbert space \(\mathcal H\), let
\(Q:\mathbb C^m\to\mathcal H\) be an isometry, and let
\(D=\operatorname{diag}(\nu_1,\ldots,\nu_m)\) be real. Write
\(\widehat\nu_1\ge\cdots\ge\widehat\nu_m\) for the decreasing
rearrangement of its entries and put \[
 E=TQ-QD,\quad e=\|E\|,\quad h=\|E\|_{\rm HS},\quad
 M=Q^*TQ,\quad C=T|_{{\rm ran}(Q)^\perp},
\] where the last expression denotes compression. Let \(\xi_j\) and
\(\zeta_j\) be the decreasing eigenvalues of \(M\) and \(T\),
respectively. Suppose \(\mu>0\), \(0<c_0\le C_0\), and a set
\(I\subset\{1,\ldots,m\}\) satisfy \[
 c_0\mu\le\widehat\nu_j\le C_0\mu\quad(j\in I),\qquad
 \sup\sigma(C)\le c_0\mu/2,\qquad e\le c_0\mu/4.
\tag{5.8}
\] There are numbers \(\epsilon_j=|\xi_j-\widehat\nu_j|\) with \[
 \sum_{j=1}^m\epsilon_j^2\le h^2,\qquad
 \max_j\epsilon_j\le e,
\tag{5.9}
\] such that, at the same ordered indices \(j\in I\), \[
 0\le\zeta_j-\xi_j\le\frac{4e^2}{c_0\mu},\qquad
 |\zeta_j^2-\widehat\nu_j^2|
 \ll_{c_0,C_0}\mu\epsilon_j+e^2.
\tag{5.10}
\] In particular, \[
 \sum_{j\in I}|\zeta_j^2-\widehat\nu_j^2|^2
 \ll_{c_0,C_0}\mu^2h^2+|I|e^4.
\tag{5.11}
\]

\textbf{Proof.}

The identities \(M-D=Q^*E\) and \((I-QQ^*)TQ=(I-QQ^*)E\) bound both
blocks by \(E\) in operator and Hilbert--Schmidt norm. The Hermitian
Hoffman--Wielandt inequality, in decreasing order, and Weyl's inequality
give (5.9); see {[}9{]}. For \(j\in I\), \(\xi_j\ge3c_0\mu/4\), so its
gap above \(C\) is at least \(c_0\mu/4\). Lemma 5.2 proves the first
inequality in (5.10) without reindexing. Also
\(\xi_j\le(C_0+c_0/4)\mu\), and the Schur shift is at most \(c_0\mu/4\),
so all three roots are positive and \(O_{c_0,C_0}(\mu)\). Factoring
differences of squares proves the second inequality. Squaring and
summing proves (5.11). \(\square\)

We will also use the elementary sorting contraction. If
\(p_1\ge\cdots\ge p_m\) and \(|x_i-p_i|\le u\) for all \(i\), then their
decreasing rearrangement satisfies \[
 |\widehat x_j-p_j|\le u\qquad(1\le j\le m).
\tag{5.12}
\] Indeed the first \(j\) entries of the original list are at least
\(p_j-u\), while all entries with index at least \(j\) are at most
\(p_j+u\). These two counts prove (5.12), including ties. Thus a
comparison of ordered values need not bound the permutation of labels.

\section{The signed molecule frame}\label{the-signed-molecule-frame}

Fix \(0<\theta<1/2\) and a dyadic scale \(B\) satisfying

\[
 X^\theta/\log X\le B\le X^\theta,
\tag{6.1}
\]

and retain all allowed centres \(c\le C_\star B\), where \(C_\star>4\)
is fixed. Let \(V_Be_c=f_c\), \(D_B=\operatorname{diag}(\nu_c)\), and

\[
 J_B=G_{S,X}V_B-V_BD_B,\qquad
 \Gamma_B=V_B^*V_B.
\tag{6.2}
\]

The following estimates bound the Gram matrix and the residual of this
molecule family.

All occurrences of \(X^{o(1)}\) in Sections 6--9 arise from bounded-word
divisor multiplicities. After \(S\) and \(\theta\) are fixed, only
finitely many such factors are composed. Consequently, for every fixed
\(\xi>0\), their complete product is \(O_{S,\theta,\xi}(X^\xi)\). Only
the later target-width threshold-count argument requires \(\theta>1/3\)
and chooses \(\xi<3\theta-1\). The global estimates in this section hold
throughout \(0<\theta<1/2\).

\subsection{Proposition 6.1 -- collision
budget}\label{proposition-6.1-collision-budget}

For some fixed exponent \(C_S\), uniformly in (6.1),

\[
 \|\Gamma_B-I\|
 \ll_{S,\theta}(\log X)^{C_S}
 \left(\sqrt{\frac BX}+\frac{B^2}{X}\right)=o(1),
\tag{6.3}
\]

\[
 \|J_B\|_{\rm HS}^2\ll_{S,\theta}B(\log X)^{C_S},
 \qquad
 \boxed{
 \|J_B\|^2\ll_{S,\theta}(\log X)^{C_S}
 \left(1+\frac{B^2}{\sqrt X}\right).}
\tag{6.4}
\]

\textbf{Proof.}

We first work with the raw full-star vectors \(\widetilde f_c\) and raw
residuals \(\widetilde g_c=(A_{S,X}-\nu_c)\widetilde f_c\); projection
and normalization will be estimated at the end. Their support dictionary
is

\[
 c,\quad cp,\quad cq,\quad cqp,\quad c/q,\quad(c/q)p,
 \qquad p>Y,\quad q\le Y,
\tag{6.4a}
\]

with \(q\mid c\) for a down-step. A signed raw residual has one further
small-prime edge, and no coordinate on its own full principal molecule.
We use the coefficients in (4.17b), keeping the outer down-leaf factor
\(q^{-1}\).

First consider the Gram matrix. If two source centres are
prime-adjacent, each boundary star belongs to the other molecule.
Self-adjointness gives \[
 (\nu_c-\nu_d)\langle\widetilde f_d,\widetilde f_c\rangle
 =\langle\widetilde g_d,\widetilde f_c\rangle
  -\langle\widetilde f_d,\widetilde g_c\rangle.
\] Only first-exit interiors occur in these pairings. Their norms are
\(O(\sqrt{c/\sqrt X})\) and \(O(\sqrt{d/\sqrt X})\), while the raw
residuals are polylogarithmically bounded by Proposition 4.2. The two
roots are separated by \(\gg\max(\mu_c,\mu_d)\). If the centres are not
prime-adjacent, their boundary stars do not intersect the other
molecule. Their interiors can share at most two target stars: solve
\(cq^{\pm1}=dr^{\pm1}\). On any such target the complete response has
norm \(O(1/\mu_c)\), respectively \(O(1/\mu_d)\), since the one-target
coupling is a partial coordinate isometry and the target resolvent gap
is \(\gg\mu_c\). Consequently \[
 |\langle\widetilde f_c,\widetilde f_d\rangle|
 \ll L^C
 \begin{cases}
  \sqrt{cd}/X^{3/4},&c,d\text{ prime-adjacent},\\
  1/(\mu_c\mu_d),&c,d\text{ share a target but are not adjacent},\\
  0,&\text{otherwise},
 \end{cases}
 \qquad c\ne d.
\tag{6.5}
\]

For the first matrix use the Schur weight \(w_c=c^{-1/2}\). An
up-neighbour \(d=cq\le C_\star B\) contributes \(c/X^{3/4}\) to the
weighted row; there are at most \(C_\star B/c\) such neighbours.
Down-neighbours contribute the same weight and have at most
\(\omega(c)\) choices. The other matrix has ordinary row sum at most
\(L^C B^2/X\), using \(\mu_c^{-1}\ll\sqrt{cL/X}\). Thus \[
 \|\widetilde V_B^*\widetilde V_B-I\|
 \ll L^C\left(\frac{B}{X^{3/4}}+\frac{B^2}{X}\right)
 \ll L^C\left(\sqrt{\frac BX}+\frac{B^2}{X}\right).
\tag{6.6}
\] This controls the complete raw vectors, including their boundary
kernels.

For the residual operator, take two distinct sources \(c,d\). A
centre-type equality has the form \[
 cu_1/u_2=dv_1/v_2,\qquad
 \frac dc=\frac{u_1v_2}{u_2v_1},
\tag{6.7}
\] where each side uses at most two prime steps. Denominator slots
divide the source at the step where they are removed. There are a
bounded number of orientations, and at most \(L^4\) source-dividing
choices for each. Since \(c\ne d\), at least two of the four prime slots
are fixed by the reduced quotient; a free prime must occupy one slot on
each side. There is therefore at most one free common small prime, of
range at most \(Y\). This gives \(O(YL^C)\) representations, including
the common-descendant multiplicity.

For leaf-type equalities the same large prime occurs on both sides. On a
source piece indexed by \(\ell_c\), the leaf range is \(p\le X\ell_c/c\)
and the coefficient is \(O((\ell_c d_c)^{-1})\): take \(\ell_c=1\) for
up-leaves and inner down-leaves, and \(\ell_c=q\) for an outer down-leaf
segment. When no free common small prime remains, summing \(p\) gives at
most \(XL^C\min(\ell_c/c,\ell_d/d)\) choices. Their weighted
contribution is bounded using the exact inequality \[
 \frac{\min(\ell_c/c,\ell_d/d)}{\ell_c\ell_d}
 \le\frac1{\max(c,d)}.
\] Thus the extended outer down-leaf range retains its reciprocal
down-prime factor. If a common small prime also remains, an inner
down-leaf segment can have a larger product cutoff. We use the safe
bound \(XL^C\) for the number of prime pairs, with coefficients
\(O(d_c^{-1})\) and \(O(d_d^{-1})\), instead of claiming the preceding
smaller range. Centre and leaf residuals have disjoint large-prime
signatures.

Together with the diagonal bound from Proposition 4.2, the two
off-diagonal residual-Gram row bounds are \[
 \sum_{d\le C_\star B}
 O\!\left(\frac{YL^C}{\mu_c\mu_d}\right)
 \ll L^C\frac{B^2}{\sqrt X},
\tag{6.8a}
\] and \[
 \sum_{d\le C_\star B}
 O\!\left(\frac{XL^C}{d_cd_d}\right)
 \ll L^C\frac{B^3}{X}
 \le L^C\frac{B^2}{\sqrt X}.
\tag{6.8b}
\] The Schur test proves the signed raw-residual operator bound in
(6.4). Its Hilbert--Schmidt bound is the sum of the one-source
estimates.

It remains to pass to the actual projected columns. Let \(Z_B\) have
columns \(z_c\), and let \(N_B\) be diagonal with entries
\((1-\|z_c\|^2)^{-1/2}\). Exactly, \[
 V_B=P_{\mathcal R}\widetilde V_BN_B,\qquad
 J_B=(P_{\mathcal R}\widetilde J_B-P_{\mathcal R}H_{S,X}Z_B)N_B.
\tag{6.8c}
\] By (4.10), \[
 \|Z_B\|_{\rm HS}^2
 \ll L^C\left(\frac{B^2}{X^{3/2}}+\frac{B^4}{X^2}\right),
 \qquad
 \|H_{S,X}Z_B\|_{\rm HS}^2
 \ll L^C\left(\frac{B^2}{X}+\frac{B^4}{X^{3/2}}\right).
\tag{6.8d}
\] The first is \(o(1)\) and is \(O(L^C B^2/X)\). Consequently (6.6)
survives the Gram subtraction \(Z_B^*Z_B\) and the diagonal
normalization, proving (6.3).

The kernel-driven raw residual has squared Hilbert--Schmidt norm at most
\(L^C B^3/X^{3/2}\), by (4.17a) and the extra \(\|H_{S,X}\|/\mu_c\)
factor in its target response. This and the second bound in (6.8d) are
\(O(L^C(1+B^2/\sqrt X))\) in operator-norm squared and \(O(BL^C)\) in
Hilbert--Schmidt norm squared, because \(B/\sqrt X\to0\). Normalization
has the same or a smaller cost. These estimates complete (6.4) for the
full projected residual. The \(B^2/\sqrt X\) term retains the coherent
prime-source rectangle. \(\square\)

Because of (6.3), the symmetric reorthonormalization

\[
 Q_B=V_B\Gamma_B^{-1/2}
\tag{6.9}
\]

is defined for large \(X\). Put

\[
 E_B=G_{S,X}Q_B-Q_BD_B.
\tag{6.10}
\]

\subsection{Corollary 6.2 -- signed prefix
budget}\label{corollary-6.2-signed-prefix-budget}

Uniformly in (6.1),

\[
 \boxed{
 \|E_B\|_{\rm HS}^2\ll_{S,\theta}B(\log X)^{C_S},
 \qquad
 \|E_B\|^2\ll_{S,\theta}(\log X)^{C_S}
 \left(1+\frac{B^2}{\sqrt X}\right).}
\tag{6.11}
\]

\textbf{Proof.}

Apply Lemma 5.1 to Proposition 6.1. \(\square\)

The Hilbert--Schmidt bound in (6.11) controls the number of bad cluster
boundaries. The operator bound controls the self-energy after
elimination of the separated complement, where its coherent term is
divided by a root-scale gap. The factor \(1+B^2/\sqrt X\) is retained in
that estimate.

\subsection{Lemma 6.3 -- the prefix as an energy-weighted
graph}\label{lemma-6.3-the-prefix-as-an-energy-weighted-graph}

Let \(\mathcal P_B\) be the span of the positive star modes with allowed
centres \(c\le C_\star B\), let \(\Pi_B\) be its orthogonal projection,
and write \(\Lambda_B=L_{S,X}|_{\mathcal P_B}\). For all sufficiently
large \(X\), the map \(W_B=\Pi_BV_B\) is invertible, and
\({\rm ran}\,Q_B={\rm ran}\,V_B\) is the graph of \[
 T_B=(I-\Pi_B)V_BW_B^{-1}:
 \mathcal P_B\longrightarrow\mathcal P_B^\perp.
\tag{6.12}
\] Moreover \[
 \boxed{
 \|T_B\|^2\ll_{S,\theta}L^{C_S}\frac B{\sqrt X}=o(1),
 \qquad
 \|T_B\Lambda_B^{1/2}\|^2
 \ll_{S,\theta}L^{C_S}\sqrt{\frac BL}=o(\mu_B).}
\tag{6.13}
\] The largest forest eigenvalue on \(\mathcal P_B^\perp\) is
\(\sqrt{d_{S,X}(c_B)}\), where \(c_B\) is the first allowed centre above
\(C_\star B\).

\textbf{Proof.}

Let \(U_Be_c=u_c^+\), and identify \(\Lambda_B\) on the source space
with \(\widehat\Lambda_B=\operatorname{diag}(\mu_c)\). The coefficient
table following (4.17b) gives both \[
 \|V_B-U_B\|^2\ll L^C\frac B{\sqrt X},
 \qquad
 \|(V_B-U_B)\widehat\Lambda_B^{1/2}\|^2
 \ll L^C\sqrt{\frac BL}.
\tag{6.14}
\] Here are the row and column counts for the weighted estimate; the
unweighted estimate follows from the same counts without the column
factor \(\sqrt{\mu_c}\).

\begin{itemize}
\tightlist
\item
  An up-centre row has at most \(\omega(n)\le L\) source
  representations. Its weighted column squared mass is
  \(O(\pi_S(Y)/\mu_c)\ll\sqrt{c/L}\).
\item
  A down-centre coefficient is \(O((q\sqrt{\mu_c})^{-1})\). The matrix
  of weights \(q^{-1}\) has logarithmic row and column sums. Replacing
  \(\mu_c\) by its prefix minimum bounds its squared norm by
  \(L^C/\min\mu_c\).
\item
  An up-leaf row has at most \(L\) source representations after its
  unique large prime is removed. Its weighted column squared mass is
  \(O(\mathcal P_Y/\mu_c)\).
\item
  A down-leaf row has at most \(C_\star B\) sources. The inner and outer
  segments each have weighted column squared mass \(O(L^C/\mu_c)\); on
  the outer segment use \(d_{c/q}\ll qd_c\) with its coefficient
  \(q^{-1}d_c^{-1}\). Their squared norms are at most
  \(L^C B/\min\mu_c\).
\end{itemize}

The last bound is at most \(L^{C'}\sqrt{B/L}\), since \(B/\sqrt X\to0\).
The signed boundary coefficients differ from \(u_c^+\) by
\(O(c/\sqrt X)\), and their weighted squared mass is at most
\(L^C c^{3/2}/\sqrt X\). The boundary-kernel contribution has weighted
Hilbert--Schmidt mass at most \(L^C B^{3/2}/X\), by (4.17a); its target
response has the extra factor \(\|H\|/\mu_c=o(1)\). Finally projection
is a contraction fixing \(U_B\), and normalization adds only the
diagonal error \(O(\|z_c\|^2)\). These estimates prove (6.14).

It follows that \(U_B^*W_B=I+o(1)\), proving invertibility and the graph
representation. Put \(Z_B'=(I-\Pi_B)V_B\). In particular \[
 \mu_c\|Z_B'e_c\|^2\ll L^C\sqrt{c/L},
\tag{6.15}
\] and the operator estimate in (6.14), rather than only this column
bound, gives \[
 \|Z_B'\widehat\Lambda_B^{1/2}\|^2
 \ll L^C\sqrt{B/L}.
\tag{6.16}
\]

To move the energy weight through \(W_B^{-1}\), set \(A_B=U_B^*W_B-I\).
Its signed off-diagonal entries are nonzero only for prime-adjacent
centres. After conjugation by \(\widehat\Lambda_B^{1/2}\), their bounds,
with source \(a\) and output \(b\), are \[
 C\sqrt{\frac LX}
 \begin{cases}
  (ab)^{1/4},&b=aq,\\
  b^{3/4}a^{-1/4},&b=a/q.
 \end{cases}
\] The Schur weight \(a^{-1/2}\) gives row and column sums
\(L^C B^{3/4}/\sqrt X\). The diagonal normalization and source-amplitude
terms have size \(O(B/\sqrt X)\); these terms must also be retained. The
kernel-driven positive response has Hilbert--Schmidt norm at most
\(L^C B^{3/2}/X\), and conjugation costs at most \(O(B^{1/4})\). Thus
the sufficient conjugated bound is \[
 \|\widehat\Lambda_B^{-1/2}A_B\widehat\Lambda_B^{1/2}\|
 \ll L^C\frac B{\sqrt X}=o(1).
\tag{6.17}
\] Indeed \(B^{7/4}/X\le B/\sqrt X\) on this range.

The inverse conjugation is therefore uniformly bounded, and \[
 \begin{aligned}
 \widehat\Lambda_B^{-1/2}(I+A_B)^{-1}\widehat\Lambda_B^{1/2}
 &=(I+\widehat\Lambda_B^{-1/2}A_B\widehat\Lambda_B^{1/2})^{-1},\\
 \|T_B\Lambda_B^{1/2}\|
 &\le\|Z_B'\widehat\Lambda_B^{1/2}\|
 \,\|\widehat\Lambda_B^{-1/2}(I+A_B)^{-1}
       \widehat\Lambda_B^{1/2}\|.
 \end{aligned}
\tag{6.18}
\] Equations (6.14), (6.16), and (6.18) prove (6.13). Removing the
positive modes with centres at most \(C_\star B\) leaves forest top
\(\sqrt{d_{S,X}(c_B)}\); the other sectors are nonpositive. \(\square\)

\section{Arithmetic clusters and exact complement
elimination}\label{arithmetic-clusters-and-exact-complement-elimination}

Let

\[
 A=X^\theta,\qquad L=\log X,\qquad
 K_B=\left\lfloor\frac{B^3}{X}\right\rfloor,
\tag{7.1}
\]

and use the root scale

\[
 \mu_B^2\asymp_{S,\theta}\frac{X}{BL},
 \qquad
 \Delta_B=\frac{B}{\mu_BL}.
\tag{7.2}
\]

Since \[
 \Delta_B^2\asymp\frac{B^3}{XL}=\frac{K_B}{L},
\] the quantity \(\Delta_B\) is the root width of a cluster of \(K_B\)
labels; the derivative-scale spacing between adjacent roots is
\(\asymp\Delta_B/K_B\).

\subsection{Proposition 7.1 -- target-width prime
clusters}\label{proposition-7.1-target-width-prime-clusters}

Suppose \(21/61<\theta<1/2\). Uniformly for \(B\) in (6.1), if allowed
centres \(a<b\) in \([B/2,B]\) satisfy

\[
 c_1K_B\le b-a\le c_2K_B
\tag{7.3}
\]

for fixed positive \(c_1,c_2\), then

\[
 F_{S,a,X}-F_{S,b,X}
 \asymp_{S,\theta,c_1,c_2}\frac B{\log X}.
\tag{7.4}
\]

If the labelled list \(F_{S,a,X}\) is sorted into decreasing order, each
label moves by \(O_S(K_B/L^4)=o(K_B)\) places. Across any fixed number
of adjacent \(K_B\)-blocks, the target oscillation is
\(O_{S,\theta}(B/L)\).

Let \(\widehat\nu_{B,1}\ge\cdots\ge\widehat\nu_{B,m_B}\) be the
decreasing rearrangement of the molecule eigenvalues
\(\{\nu_c:c\le C_\star B\}\). Then, uniformly for every allowed
\(a\in[B/2,B]\),

\[
 \left|\widehat\nu_{B,j_S(a)}^2-F_{S,a,X}\right|
 \ll_{S,\theta}\frac BL.
\tag{7.4a}
\]

\textbf{Proof.}

Put

\[
 x=X/b,\qquad h=X/a-X/b.
\]

Then \(x\asymp X/B\), \(h\asymp B\), and

\[
 \frac{\log h}{\log x}
 =\frac{\theta}{1-\theta}+o(1)>\frac{21}{40}.
\tag{7.5}
\]

Two classical inputs give a two-sided short-interval count. Baker,
Harman, and Pintz {[}16{]} prove, in an equivalent forward-interval
form, \[
 \pi(z+z^{21/40})-\pi(z)\gg\frac{z^{21/40}}{\log z}
\] for all large \(z\). Greedily partition \([x,x+h]\) into consecutive
blocks \([z,z+z^{21/40}]\), discarding only the final incomplete block.
Because \(h/x\to0\), all block lengths and logarithms are uniformly
comparable to \(x^{21/40}\) and \(\log x\). Summing the block bounds
gives the lower half of

\[
 \pi(x+h)-\pi(x)\asymp_\theta\frac{h}{\log x},
\tag{7.6}
\]

uniformly whenever \(h/x^{21/40}\to\infty\) and \(h=o(x)\); the upper
half is the Brun--Titchmarsh inequality {[}12{]}, since by (7.5) the
ratio \(\log h/\log x\) is bounded below by a fixed \(\theta\)-constant.
Integer parts cost \(O(1)\), and deleting the fixed set \(S\) does not
change the interval count for large \(X\). Thus the prime-count
difference is \(\asymp_{S,\theta}B/L\).

The square-root boundary cancels between the two star degrees. Lemma 4.3
gives \(|M_{S,a,X}-M_{S,b,X}|\ll_{S,\theta}L=o(B/L)\), proving (7.4). If
\(b-a\ge K_B/L^4\), the interval length
\(h_{\mathrm{sort}}\asymp B/L^4\) still satisfies

\[
 \frac{h_{\mathrm{sort}}}{x^{21/40}}
 \asymp\frac{X^{(61/40)(\theta-21/61)}}{(\log X)^4}\to\infty,
\]

so the lower half of (7.6) applies and

\[
 F_{S,a,X}-F_{S,b,X}\gg_{S,\theta}B/L^5>0.
\]

Thus an inversion in the labelled target list can involve only centres
in an interval of length \(K_B/L^4\). A fixed finite prime deletion
changes the number of labels in such an interval by at most a fixed
factor, so sorting moves each label by \(O_S(K_B/L^4)=o(K_B)\)
positions. The upper oscillation bound follows from the upper half of
(7.6), applied across a fixed number of \(K_B\)-blocks, together with
Lemma 4.3.

The sorting statement holds throughout the full retained prefix
\(c\le C_\star B\). Uniform PNT at fixed multiplicative scales separates
labels outside an overlapping dyadic neighborhood by \(\gg X/(BL)\),
while the preceding short-interval argument handles the overlapping
neighborhoods. Thus no distant label can cross a target in \([B/2,B]\).

Finally Proposition 4.2 gives, uniformly for \(c\asymp B\),

\[
 |\nu_c^2-F_{S,c,X}|=o_{S,\theta}(B/L^5).
\]

This error is smaller than the separation just used, so sorting the
\(\nu_c\) has the same \(O_S(K_B/L^4)\) label displacement. The target
oscillation bound then proves (7.4a). \(\square\)

\subsection{Lemma 7.2 -- quantitative cluster-boundary
transport}\label{lemma-7.2-quantitative-cluster-boundary-transport}

Let \(x_1\ge\cdots\ge x_m\) and \(y_1\ge\cdots\ge y_m\), and let
\(K\to\infty\) with \(K=o(m)\). Suppose that at all but \(N\) grid
boundaries \(b=rK\),

\[
 |N_x(y_b)-b|\le C_0K,
\tag{7.6a}
\]

where \(N_x(t)=\#\{i:x_i\ge t\}\). If the target oscillation across any
fixed number of adjacent grid blocks is at most \(\eta\), then

\[
 \#\{i:|x_i-y_i|>C\eta\}
 \ll_{C_0}K(N+1).
\tag{7.6b}
\]

\textbf{Proof.} Put \(R=\lceil C_0\rceil+2\), and discard every block
within \(R\) grid steps of a bad boundary. These blocks contain
\(O_{C_0}(KN)\) indices. For an index \(i\) in a remaining block, choose
good grid boundaries \(b_-<i<b_+\) at distances between \(RK\) and
\((R+1)K\). Equation (7.6a) gives

\[
 N_x(y_{b_-})<i\le N_x(y_{b_+}),
\]

and hence \(y_{b_+}\le x_i\le y_{b_-}\). The target-oscillation
hypothesis gives \(|x_i-y_i|\le C\eta\). The two outer incomplete block
neighborhoods cost \(O_{C_0}(K)\) further indices. \(\square\)

The elementary scale facts used below are

\[
 \frac{B}{\sqrt X}\to0,\qquad
 \frac{\|H_{S,X}\|}{\mu_B}\to0,\qquad
 \frac{(\log X)^C}{\mu_B}=o(\Delta_B),
\tag{7.7}
\]

\[
 K_B/(\log X)^C\to\infty,\qquad K_B=o(B),
\tag{7.8}
\]

uniformly in (6.1). The lower limit in (7.8) uses \(\theta>21/61>1/3\);
the other limits use \(\theta<1/2\).

Write

\[
 M_B=Q_B^*G_{S,X}Q_B,\qquad
 C_B=(I-Q_BQ_B^*)G_{S,X}(I-Q_BQ_B^*),
\]

\[
 R_B=(I-Q_BQ_B^*)G_{S,X}Q_B.
\tag{7.9}
\]

For a target centre \(a_b\in[B/2,B]\), set

\[
 z_b=\sqrt{F_{S,a_b,X}}.
\tag{7.10}
\]

\subsection{Proposition 7.3 -- separated
complement}\label{proposition-7.3-separated-complement}

For \(C_\star\) sufficiently large and all large \(X\),

\[
 \sup\sigma(C_B)\le z_b-c_{S,\theta}\mu_B
\tag{7.11}
\]

uniformly in \(B\) and \(b\).

\textbf{Proof.}

Let \(\mathcal Q_B={\rm ran}\,Q_B\). By Lemma 6.3 this is the graph of
\(T_B:\mathcal P_B\to\mathcal P_B^\perp\). The large-prime forest
reduces \(\mathcal P_B\oplus\mathcal P_B^\perp\), and its top on the
second summand is \(\sqrt{d_{S,X}(c_B)}\ge0\), where \(c_B\) is the
first allowed centre above \(C_\star B\). Thus the sign hypothesis in
Lemma 5.3 holds, and that lemma gives the direct Rayleigh bound

\[
 \sup\sigma(C_B)
 \le \sqrt{d_{S,X}(c_B)}
 +\|T_B\Lambda_B^{1/2}\|^2+\|H_{S,X}\|.
\tag{7.14}
\]

Here Lemma 5.3 is first applied to \(L_{S,X}+H_{S,X}=A_{S,X}\) on the
full graph of \(T_B\). The operator \(C_B\) is the further compression
of that orthogonal-complement form to
\(\mathcal R\cap\mathcal Q_B^\perp\); restricting the form can only
lower its spectral supremum. Thus (7.14) applies to the one-exit
complement used in (7.9).

Uniform PNT at the two fixed multiplicative scales gives
\(d_{S,X}(c_B)\le(2/C_\star+o(1))\mu_B^2\), whereas every target root in
\([B/2,B]\) is bounded below by a fixed multiple of \(\mu_B\). By (6.13)
and (7.7), the last two terms in (7.14) are \(o(\mu_B)\). Choose
\(C_\star\) large. This proves (7.11). \(\square\)

\section{Quantitative cluster-boundary
estimate}\label{quantitative-cluster-boundary-estimate}

The every-centre proof below uses a threshold count. We first record the
Hilbert--Schmidt cluster estimate from which that refinement starts.

\subsection{Proposition 8.1 -- quantitative almost-all
comparison}\label{proposition-8.1-quantitative-almost-all-comparison}

Fix \(21/61<\theta<1/2\), put \(A=X^\theta\), and let \[
 \mathcal E_B=\left\{a\in V_S(X): B/2\le a\le B,\
 \left|\lambda_{j_S(a)}(A_{S,X})^2-F_{S,a,X}\right|
 >C_{S,\theta}B/\log X\right\}.
\] For a sufficiently large fixed exponent \(D=D(S,\theta)\), \[
 |\mathcal E_B|
 \ll_{S,\theta}(\log X)^D
 \left(\frac X{B^2}+\frac{B^3}{X}\right).
\tag{8.9}
\] Consequently the union of these exceptional sets over
\(A/\log X\le B\le A\) has the same form with \(B=A\), up to a further
power of \(\log X\).

\textbf{Proof.} We first prove the result for \(G_{S,X}\). Restrict to

\[
 A/L\le a\le A,\qquad A=X^\theta,
\tag{8.1}
\]

and decompose this interval into dyadic centre bands \([B/2,B]\). Fix
one such band. Let \(\xi_{B,1}\ge\cdots\ge\xi_{B,m_B}\) be the
eigenvalues of \(M_B\), and retain the notation \(\widehat\nu_{B,k}\)
from Proposition 7.1. Corollary 6.2 and (5.5) give

\[
 \sum_{k=1}^{m_B}|\xi_{B,k}-\widehat\nu_{B,k}|^2
 \le\|M_B-D_B\|_{\rm HS}^2
 \ll_{S,\theta}BL^{C_S}.
\tag{8.2}
\]

Put \(K=K_B\), and list the allowed labels in the band in increasing
order. At a grid boundary \(b=rK\), compare the tail count of the
\(\xi_{B,k}\)'s at the target root \(z_b=\sqrt{F_{S,a_b,X}}\) with its
arithmetic index. If this count is wrong by more than a fixed multiple
of \(K\), then Proposition 7.1 forces at least \(K\) ordered pairs in
(8.2) to move by \(\gg_{S,\theta}\Delta_B\). Choosing a disjoint
subfamily of bad boundaries gives

\[
 N_B
 \ll_{S,\theta}
 \frac{BL^{C_S}}{K\Delta_B^2}
 \ll_{S,\theta}\frac{BL^{C_S+1}}{K^2},
\tag{8.3}
\]

where \(N_B\) denotes the number of bad grid boundaries and
\(\Delta_B^2\asymp K/L\). This is the step at which an exceptional set
enters: (8.2) controls the total squared displacement, not its maximum.

It remains to transfer the good boundary counts from the retained prefix
to the full signed one-exit operator. Proposition 7.3 separates the
complement from every target root by \(\gg_{S,\theta}\mu_B\). For \(z\)
in the target window, exact Schur elimination and (6.11) give

\[
 \left\|R_B^*(z-C_B)^{-1}R_B\right\|
 \ll_{S,\theta}
 \frac{L^{C_S}}{\mu_B}
 \left(1+\frac{B^2}{\sqrt X}\right).
\tag{8.4}
\]

Relative to the root width this is

\[
 \frac{\|R_B^*(z-C_B)^{-1}R_B\|}{\Delta_B}
 \ll_{S,\theta}L^{C_S+1}
 \left(\frac1B+\frac B{\sqrt X}\right)=o(1),
\tag{8.5}
\]

uniformly for \(A/L\le B\le A\). Sylvester inertia therefore changes the
prefix count only across a root interval of width \(o(\Delta_B)\).
Proposition 7.1 shows that such an interval contains \(O_{S,\theta}(K)\)
target roots. Hence, outside the \(N_B\) boundaries counted in (8.3),

\[
 |N_G(F_{S,a_{rK},X})-rK|\ll_{S,\theta}K,
\tag{8.6}
\]

where \(N_G(t)=\#\{j:\rho_j(G_{S,X})^2\ge t\}\), with the fixed offset
of the dyadic band understood. Lemma 7.2 and the oscillation estimate in
Proposition 7.1 now give

\[
 \rho_{j_S(a)}(G_{S,X})^2
 =F_{S,a,X}+O_{S,\theta}(a/L)
\tag{8.7}
\]

outside a set of size

\[
 \ll_{S,\theta}K(N_B+1)
 \ll_{S,\theta}
 \frac{XL^{C_S+1}}{B^2}+\frac{B^3}{X}.
\tag{8.8}
\]

Finally choose a fixed \(\varepsilon\) with
\(0<\varepsilon<1/2-\theta\). Theorem 3.2 transfers (8.7) from
\(G_{S,X}\) to the full adjacency \(A_{S,X}\) at an additional cost
\(O_{S,\theta}(a/L)\). Summing (8.8) over the dyadic bands
\(A/L\le B\le A\) gives

\[
 \ll_{S,\theta}
 L^{D_{S,\theta}}
 \left(\frac X{A^2}+\frac{A^3}{X}\right)
\]

exceptions. This proves (8.9). \(\square\)

\section{Buffered threshold counts and proof of Theorem
1.1}\label{buffered-threshold-counts-and-proof-of-theorem-1.1}

To compare eigenvalues at the cluster root width \(\Delta_B\), we
separate the coherent common-descendant interactions into couplings with
spectrally distant molecules and interactions within the target band.

Put \[
 L=\log X,\qquad B/2\le a\le B,\qquad
 \mu_B^2\asymp\frac{X}{BL},
\] and define the target label and root widths \[
 K_B=\frac{B^3}{X},\qquad
 \Delta_B=\frac{B}{\mu_BL},\qquad
 \Delta_B^2\asymp\frac{B^3}{XL}.
\tag{9.1}
\] In the range \(21/61<\theta<1/2\), \(K_B\) is a fixed positive power
of \(X\).

\subsection{Lemma 9.1 -- buffered exterior
elimination}\label{lemma-9.1-buffered-exterior-elimination}

Choose fixed \(0<c_-<1/2<1<C_+<C_\star\), and retain labels in \[
 \mathcal A_B=\{c:c_-B\le c\le C_+B\}.
\tag{9.2}
\] For thresholds in a fixed root interval containing the targets for
\(B/2\le a\le B\), the exterior spectrum is separated by \(\gg\mu_B\).
Its inertia contribution is constant, and its Schur self-energy
satisfies \[
 \frac{\|\Sigma_{\rm out}(t)\|}{\Delta_B}
 \ll_{S,\theta}X^{o(1)}
 \left(\frac1B+\frac B{\sqrt X}\right)=o(1).
\tag{9.3}
\]

\textbf{Proof.}

Use the orthogonal coordinates \({\rm ran}\,Q_B\oplus
(\mathcal R\cap{\rm ran}\,Q_B^\perp)\). In these coordinates \(G\) has
blocks \(M=D_{\rm prefix}+Q_B^*E_B\), \(R=(I-Q_BQ_B^*)E_B\), and
\(C_B\). Proposition 7.3 puts \(C_B\) below the whole target interval
after \(C_\star\) is chosen sufficiently large.

For labels outside the buffer, \(\nu_c/\mu_c=1+o(1)\) and PNT at fixed
multiplicative scales put \(c<c_-B\) above the target interval and
\(c>C_+B\) below it, with a gap \(\gg\mu_B\). Thus
\(\operatorname{diag}(\nu_c:c\notin\mathcal A_B)\oplus C_B\) is gapped
on both sides of every target threshold. The actual exterior differs
from this reference by \(O(\|E_B\|)\). By (6.11), \[
 \frac{\|E_B\|^2}{\mu_B^2}
 \ll L^C\left(\frac BX+\frac{B^3}{X^{3/2}}\right)=o(1).
\] The homotopy multiplying this difference by a parameter in \([0,1]\)
therefore preserves the gap and its inertia. At parameter zero the
above-threshold exterior count is exactly the number of allowed labels
\(c<c_-B\), since \(C_B\) and the later labels are below the threshold.
This identifies the constant offset \(r_B\) with the arithmetic prefix
count.

The coupling from the retained buffer to the exterior is \(O(\|E_B\|)\),
because \(D_{\rm prefix}\) is diagonal. Two-sided Schur elimination
gives \[
 \|\Sigma_{\rm out}(t)\|
 \ll\frac{\|E_B\|^2}{\mu_B}
 \ll\frac{L^C}{\mu_B}
       \left(1+\frac{B^2}{\sqrt X}\right).
\] Divide by \(\Delta_B=B/(\mu_B L)\) to obtain (9.3). The coherent
\(g=1\) prime rectangle is included in the coupling to the distant
exterior, so its contribution is bounded through this Schur self-energy.
\(\square\)

\subsection{Lemma 9.2 -- internal core
budget}\label{lemma-9.2-internal-core-budget}

Let \(D_B=\operatorname{diag}(\nu_c:c\in\mathcal A_B)\). The fixed local
block, before adding its exterior self-energy, has an exact
decomposition \[
 D_B+\mathcal K_{B,\mathrm{int}}+\mathcal R_{B,\mathrm{noncoh}},
\tag{9.4}
\] with \[
 \boxed{
 \|\mathcal K_{B,\mathrm{int}}\|_{\rm HS}^2
 \ll_{S,\theta}X^{o(1)}\Delta_B^2,\qquad
 \|\mathcal R_{B,\mathrm{noncoh}}\|
 \le X^{o(1)}=o(\Delta_B).}
\tag{9.5}
\] The first term includes the coherent entries and the small kernel,
projection, and Gram corrections, including entries introduced by
reorthonormalization. As usual, the combined \(X^{o(1)}\) is
\(O_{S,\theta,\xi}(X^\xi)\) for each fixed \(\xi>0\).

\textbf{Proof.}

Use the raw splitting \(\widetilde f_a=s_a+i_a+k_a^{\rm ker}\) from
Proposition 4.2, and put \(g_a^s=(I-P_a)H_{S,X}i_a\). On the full prefix
define the complete signed-response pairing \[
 (\mathscr S_B)_{ba}=\langle s_b+i_b,g_a^s\rangle.
\] This matrix, not the selected coefficients
\(\langle u_b^+,g_a\rangle\), is the starting comparison object.

\textbf{Coherent entries.} A prime-sibling pair has the form \[
 a=gr,\qquad b=gq,\qquad r,q\text{ prime},\quad r\ne q.
\tag{9.6}
\] For a fixed retained large-prime signature, \(i_b\) has parity
\(\Omega(b)+1\), while \(g_a^s\) has parity \(\Omega(a)\). These are
opposite for a sibling pair, so \(\langle i_b,g_a^s\rangle=0\) exactly.
An edge from the boundary at \(b\) to a target at \(a\) reduces to
\(q t^\sigma=r u^\tau\). Unique factorization leaves only the common
down-target \(g\) and common up-target \(grq\). Both active and inactive
up-targets are included.

For example, if \(gr\le gq\) and \(grq>Y\), write
\(s_a=\alpha\delta_{gr}+\beta\psi_{gr}\) and put
\(z=\nu_{gr}/\mu_{gr}\), \(s=d_g/d_{gr}\), and \(t=d_{gq}/d_{gr}\).
Pairing the common-core response with \(u_{gq}^+\) gives \[
 \frac1{\sqrt2\,\mu_{gr}}\left[
  \frac{\alpha}{z}
  +\frac{z\alpha+\beta}{z^2-s}
  +\sqrt t\left\{
    \frac{\alpha+z\beta/s}{z^2-s}
    +\frac{\beta(1-1/s)}z
  \right\}\right].
\tag{9.7a}
\] For a denominator bound uniform in \(r\), put \(x=X/(gr)\) and
\(P_Y=\pi_S(Y)\). Monotonicity gives \[
 s=\frac{\pi_S(rx)-P_Y}{\pi_S(x)-P_Y}
 \ge\frac{\pi_S(2x)-P_Y}{\pi_S(x)-P_Y}
 \ge\frac{\pi_S(2x)}{\pi_S(x)}
 =2+o_{S,\theta}(1).
\tag{9.7b}
\] The second inequality uses \(\pi_S(2x)\ge\pi_S(x)>P_Y\). Since
\(z^2=1+o(1)\), \[
 |z^2-s|\ge\tfrac12
\tag{9.7c}
\] eventually. The output ratio \(t\) is not inverted; \(t=1\) is
allowed.

The coefficient table (4.17b) also covers the reverse orientation and
active common up-targets. A centre contribution is \(O(1/\mu_a)\). For
an up-target there are at most \(d_b\) output leaves, each with
coefficient \(O(1/d_a)\). For the down-target split the output leaves at
\(X/a\); the inner coefficient is \(O(1/d_a)\), and the outer
coefficient is \(O(1/(r d_a))\). Pairing with either output-star sign
therefore gives, in both orientations, \[
 |(\mathscr S_B)_{ba}|
 \ll_{S,\theta}
 \frac1{\mu_a}+\frac{\mu_b}{\mu_a^2}.
\tag{9.7}
\] This estimates the full signed output \(s_b\), since its two
coefficients are bounded, and its interior contribution has already
vanished.

For a given pair \(a,b\), the core is uniquely \(g=\gcd(a,b)\); its two
common targets are added within that entry. There are at most \(O(B/g)\)
possible sources and outputs, and \(\mu_a,\mu_b\asymp\mu_B\) in the
buffer. Hence \[
 \sum_g\ \sum_{\substack{a=gr,\ b=gq\\a,b\in\mathcal A_B}}
 |(\mathscr S_B)_{ba}|^2
 \ll\sum_g\frac{B^2}{g^2}\frac{BL}{X}
 \ll\frac{B^3L}{X}
 \asymp L^2\Delta_B^2.
\tag{9.8}
\] Thus the contributions of all cores are aggregated at the actual
matrix entries before taking the norm.

\textbf{Noncoherent entries.} If the source and output have the same
parity, only the boundary pairing can occur. Outside the sibling mask,
its nonzero entries have \(a/b=qr\) or \(b/a=qr\). Since both labels lie
in the fixed buffer, \(qr\le C_+/c_-\); each row has only boundedly many
such partners. The coefficient bound (4.17b) makes their operator norm
\(O(1/\mu_B)\).

For opposite parities only \(\langle i_b,g_a^s\rangle\) occurs. Equality
of its labels uses one prime step at \(b\) and two at \(a\). A free
common small prime uses one slot on each side, leaving \(a/b\) or
\(b/a\) equal to one prime. That prime is bounded by \(C_+/c_-\), so
there are boundedly many such partners in each row. Their
centre-coordinate sum is \(O(L^C Y/(\mu_a\mu_b))\). For leaf
coordinates, sum a possible common small prime together with the unique
large prime under their product cutoff. If the common step is upward,
its prime \(q\) and the retained prime \(p\) satisfy \(pq\ll X/B\),
giving \(O(XL^C/B)\) choices. If the common step is downward, \(q\)
divides the source and has only \(O(L)\) choices. The inner segment has
\(p\ll X/B\); the outer segment has \(p\ll Xq/B\) but retains a factor
\(q^{-1}\) from each outer response. Splitting inner and outer segments
therefore gives the same \(O(XL^C/B)\) weighted count. The remaining
source/output ratio is a bounded prime, so changing its orientation
changes only the fixed constant. If no free common small prime remains,
all three small-prime slots are fixed by the reduced quotient, up to
\(L^C\) bounded-word choices. Centre terms then cost
\(O(L^C/(\mu_a\mu_b))\); leaf terms satisfy the weighted-range
inequality preceding (6.8a). Summing these bounds over the at most
\(O(B)\) partners gives, in both row and column orientation, \[
 \|\operatorname{sym}(\mathscr S_B)_{\rm noncoh}\|
 \ll L^C\left(\mu_B^{-1}+\frac B{\sqrt X}+\frac{B^2}{X}\right)
 \le L^{C'}.
\] The diagonal is zero, since \(g_a^s\) is exterior to its own
molecule.

\textbf{Complete vectors and the fixed local matrix.} Let
\(\widetilde J_B\) be the raw full residual synthesis matrix. Equation
(4.17a) gives \(\sum_a\|k_a^{\rm ker}\|^2\ll L^C B^2/X^{3/2}\). The
kernel-driven residual has squared Hilbert--Schmidt norm
\(O(L^C B^3/X^{3/2})\). Since \(\|\widetilde V_B\|=O(1)\) and
\(\|\widetilde J_B\|_{\rm HS}^2\ll BL^C\), it follows that \[
 \|\widetilde V_B^*\widetilde J_B-\mathscr S_B\|_{\rm HS}^2
 \ll L^C B^3/X^{3/2}.
\] Next use the exact projection identities (6.8c), including \(Z_B\),
\(H Z_B\), and \(N_B\). Equations (6.8d) bound their total paired-matrix
cost. Finally (5.5a), on the full prefix before local compression,
prices the Gram correction. Combining the three costs gives \[
 \left\|Q_B^*G_{S,X}Q_B-D_{\rm prefix}
       -\operatorname{sym}(\mathscr S_B)\right\|_{\rm HS}^2
 \ll L^C\left(\frac{B^2}{X}+\frac{B^4}{X^{3/2}}\right)
 =o(\Delta_B^2).
\tag{9.9}
\] For projection, the terms \(Z_B^*\widetilde J_B\) and
\((P_{\mathcal R}\widetilde V_B)^*H Z_B\) cost, respectively,
\(L^C(B^3/X^{3/2}+B^5/X^2)\) and \(L^C(B^2/X+B^4/X^{3/2})\);
normalization is smaller. For the Gram term use (5.5b) and
\(B/\sqrt X=o(1)\). The ratio of the displayed majorant to
\(\Delta_B^2\) is \(O(L^{C+1}(1/B+B/\sqrt X))\), which tends to zero.

Restrict (9.9) to the buffer. Define \(\mathcal R_{B,\mathrm{noncoh}}\)
to be the noncoherent part of \(\operatorname{sym}(\mathscr S_B)\), and
\(\mathcal K_{B,\mathrm{int}}\) to be its coherent part plus the exact
matrix difference in (9.9). This defines (9.4) on the same coordinate
space and proves (9.5). The matrix difference in (9.9) accounts for the
additional entries introduced by Gram conjugation. \(\square\)

\subsection{Proposition 9.3 -- threshold-count
comparison}\label{proposition-9.3-threshold-count-comparison}

Let \(N_G(t)\) count positive one-exit eigenvalues at least \(t\), and
let \(N_D(t)\) count entries of \(D_B\) at least \(t\). There is an
integer \(r_B\), independent of \(t\) in the target window, such that \[
 r_B+N_D(t+2\Delta_B)-X^{o(1)}
 \le N_G(t)
 \le r_B+N_D(t-2\Delta_B)+X^{o(1)}.
\tag{9.10}
\]

\textbf{Proof.} Lemma 9.1 and Sylvester inertia reduce the full count at
each fixed threshold to the local matrix (9.4), with the constant
higher-energy exterior count \(r_B\), at an operator cost
\(o(\Delta_B)\). Apply Hoffman--Wielandt only to the fixed matrix
\(\mathcal K_{B,\mathrm{int}}\). A root that crosses a threshold by more
than \(\Delta_B\) spends at least \(\Delta_B^2\) of (9.5), so at most
\(X^{o(1)}\) roots can do so. The noncoherent term and the exterior
Schur term consume the other root-width unit. \(\square\)

\textbf{Proof of Theorem 1.1.} Proposition 7.1 implies, uniformly for
every allowed \(a\in[B/2,B]\), \[
 \begin{aligned}
 r_B+N_D(\nu_a-c\Delta_B)-j_S(a)&\gg_{S,\theta}K_B,\\
 j_S(a)-r_B-N_D(\nu_a+c\Delta_B)&\gg_{S,\theta}K_B
 \end{aligned}
\tag{9.11}
\] for a sufficiently large fixed \(c\). To see the margin, first fix a
positive integer \(m\), then take \(mK_B\) allowed labels on either side
of \(a\). A fixed finite deletion set has bounded gaps between allowed
integers, so these labels lie within \(O_S(mK_B)\) in centre distance.
The upper target-oscillation estimate in Proposition 7.1 places all
their squared targets within \(C_{S,\theta,m}B/L\) of the target at
\(a\), and hence all their molecule roots within
\(C'_{S,\theta,m}\Delta_B\) of \(\nu_a\). Choose \(c>C'_{S,\theta,m}+2\)
after \(m\). Both label blocks are then contained in the corresponding
root window. Since \(mK_B/B\to0\), the buffered band contains these
blocks even at a dyadic endpoint. Sorting moves only \(o(K_B)\) labels,
leaving a fixed positive multiple of \(K_B\) on each side. The offset
\(r_B\) accounts for the higher-energy labels outside the local
ordering.

Since \(\theta>21/61>1/3\), \[
 X^{o(1)}=o(K_B).
\] Combining (9.10)--(9.11), with a larger fixed root-width constant,
gives \[
 N_G(\nu_a-C\Delta_B)\ge j_S(a),\qquad
 N_G(\nu_a+C\Delta_B)\le j_S(a)-1.
\tag{9.12}
\] Thus \[
 |\rho_{j_S(a)}(G_{S,X})-\nu_a|\ll_{S,\theta}\Delta_B
\] for every allowed centre in the terminal band. Squaring costs \[
 O(\mu_B\Delta_B+\Delta_B^2)=O(B/L),
\] because \(\Delta_B^2/(B/L)=B^2/X=o(1)\). Proposition 4.2 replaces
\(\nu_a^2\) by \(F_{S,a,X}\), and Theorem 3.2 transfers the result to
\(A_{S,X}\) at the same squared scale. Summing over the dyadic bands
\(X^\theta/L\le B\le X^\theta\) proves (1.8).

Lemma 4.3 gives \(M_{S,a,X}\ll_{S,\theta}\log X=o(a/\log X)\) on the
terminal band, proving Corollary 1.2. \(\square\)

\subsection{Corollary 9.4 -- terminal-band counting
rigidity}\label{corollary-9.4-terminal-band-counting-rigidity}

Under the hypotheses of Theorem 1.1, let \([B/2,B]\) be a consumed
dyadic band and put \(K_B=\lfloor B^3/X\rfloor\). There are constants
\(C_1,C_2>0\), depending only on \(S\) and \(\theta\), with the
following property. Let \(I=[u,v]\) be an interval for which \[
 [u-C_1K_B,v+C_1K_B]\subset[B/2,B],
\] and suppose that \(I_S=I\cap V_S(\infty)\) is nonempty. For \[
 J_I=\left[
  \min_{a\in I_S}F_{S,a,X}-C_2\frac B{\log X},
  \max_{a\in I_S}F_{S,a,X}+C_2\frac B{\log X}
 \right],
\] one has \[
 \left|
  \#\{k:\lambda_k(A_{S,X})^2\in J_I\}-\#I_S
 \right|
 \ll_{S,\theta}K_B.
\tag{9.13}
\]

\textbf{Proof.}

Theorem 1.1 places the eigenvalue at every rank \(j_S(a)\),
\(a\in I_S\), inside \(J_I\) once \(C_2\) is sufficiently large.
Proposition 7.1 shows that moving a fixed multiple of \(K_B\) allowed
labels past either endpoint changes the target by a fixed multiple of
\(B/\log X\), while sorting the labelled targets moves each label by
only \(o(K_B)\) places. Choose \(C_1\) after \(C_2\). Theorem 1.1 then
puts the corresponding exterior boundary eigenvalues strictly above and
below \(J_I\). Since the positive eigenvalues are ordered, only
\(O_{S,\theta}(K_B)\) ranks adjacent to the two endpoints can enter or
leave the window. This proves (9.13). \(\square\)

\section{Ordered comparison and proof of Theorem
1.3}\label{ordered-comparison-and-proof-of-theorem-1.3}

The density-one argument uses the full prefix and the maximum-norm
contraction of sorted values. Throughout this section fix
\(0<\theta<1/2\), \(L=\log X\), \(A=X^\theta\), and a dyadic scale
\(A/L\le B\le A\). Put \[
 \mathcal A_B=[B/2,B]\cap V_S(\infty),\qquad
 \mu_B=\sqrt{\frac{X}{BL}},\qquad
 \mathfrak d_{a,X}
 =|\lambda_{j_S(a)}(A_{S,X})^2-F_{S,a,X}|.
\]

\subsection{Theorem 10.1 -- ordered mean-square and tail
estimates}\label{theorem-10.1-ordered-mean-square-and-tail-estimates}

There are constants \(C,C_0,C_1,C_2>0\), depending only on \(S,\theta\),
such that, uniformly in \(B\) for all sufficiently large \(X\), \[
 \boxed{
 \sum_{a\in\mathcal A_B}\mathfrak d_{a,X}^2
 \ll_{S,\theta}XL^C+\frac{B^3}{L^2}.}
\tag{10.1}
\] More precisely, for every \(t>0\), \[
 \boxed{
 \#\{a\in\mathcal A_B:
       \mathfrak d_{a,X}>C_0B/L+C_1t\mu_B\}
 \le C_2\frac{BL^C}{t^2}.}
\tag{10.2}
\]

\textbf{Proof.}

Retain all allowed centres \(c\le C_\star B\), with \(C_\star\) a
sufficiently large fixed constant, and use \(Q_B,D_B,E_B\) from Section
6. Choose \(\theta<\vartheta<1/2\); then \(C_\star B\le X^\vartheta\)
eventually. Proposition 4.2 and Lemma 4.3 give, uniformly on this
complete prefix, \[
 \nu_c>0,\qquad
 |\nu_c^2-p_c|\ll_{S,\theta}L,\qquad p_c=\pi_S(X/c).
\tag{10.3}
\] Indeed the error in (4.9) is \(o(1)\), using \(\omega(c)\ll\log c\)
and \(C_\star B/\sqrt X\to0\).

The list \(p_c\), in arithmetic order of \(c\), is nonincreasing. Apply
(5.12) to the squared molecule energies. Since all molecule roots are
positive, sorting their squares also sorts the roots. Thus \[
 |\widehat\nu_{j_S(a)}^2-p_a|\ll L,\qquad
 |\widehat\nu_{j_S(a)}^2-F_{S,a,X}|\ll L
 \quad(a\in\mathcal A_B).
\tag{10.4}
\] The index here is the global arithmetic rank: the prefix includes
every allowed centre smaller than \(a\). No band-local reindexing or
strict separation of the \(p_c\)'s is used. Global PNT gives
\(\widehat\nu_{j_S(a)}\asymp_{S,\theta}\mu_B\).

Write \(e_B=\|E_B\|\) and \(h_B=\|E_B\|_{\rm HS}\). Corollary 6.2 gives
\[
 h_B^2\ll BL^C,\qquad
 e_B^2\ll L^C(1+B^2/\sqrt X),\qquad
 \frac{e_B^2}{\mu_B^2}
 \ll L^{C+1}\left(\frac BX+\frac{B^3}{X^{3/2}}\right)=o(1).
\tag{10.5}
\] The complementary compression is below the entire target band. To see
this without an arithmetic cluster, apply Lemmas 5.3 and 6.3 directly:
\[
 \sup\sigma(C_B)
 \le \sqrt{d_{S,X}(c_B)}
       +L^C\sqrt{B/L}+\|H_{S,X}\|,
\tag{10.6}
\] where \(c_B\) is the first allowed centre above \(C_\star B\).
Relative to \(\mu_B\), the last two terms are \(O(L^CB/\sqrt X)\) and
\(O(\sqrt B/X^{1/4})\), respectively, hence are \(o(1)\). By PNT the
first term is \(O_{S,\theta}(C_\star^{-1/2}\mu_B)\). Choose \(C_\star\)
large enough for the complement condition in (5.8). The constants in the
lower bound for the target roots are independent of this prefix factor.

Lemma 5.4, applied to \(T=G_{S,X}\), now supplies errors
\(\epsilon_j\ge0\) satisfying \[
 \sum_j\epsilon_j^2\ll BL^C,\qquad \max_j\epsilon_j\le e_B,
 \qquad
 |\rho_{j_S(a)}(G_{S,X})^2-\widehat\nu_{j_S(a)}^2|
 \ll\mu_B\epsilon_{j_S(a)}+e_B^2.
\tag{10.7}
\] Its ordered indices are unchanged by the complement elimination. In
particular the relevant eigenvalues are positive, so they are the
positive eigenvalues used in Theorem 3.2.

The deterministic Schur cost is smaller than \(B/L\): \[
 \frac{e_B^2}{B/L}
 \ll L^{C+1}\left(\frac1B+\frac B{\sqrt X}\right)=o(1).
\tag{10.8}
\] Both limits are uniform on \(A/L\le B\le A\), since \(0<\theta<1/2\)
is fixed. Also \(L=o(B/L)\). Combining (10.4), (10.7), and the
full-graph transfer (3.5) gives \[
 \mathfrak d_{a,X}
 \le C_0B/L+C_1\mu_B\epsilon_{j_S(a)}
 \quad(a\in\mathcal A_B).
\tag{10.9}
\] Squaring and summing proves (10.1), because \(\mu_B^2BL^C=XL^{C-1}\),
which is absorbed after increasing \(C\). Markov's inequality applied to
the squared errors \(\epsilon_j^2\) proves (10.2). \(\square\)

Global prime estimates suffice for this proof. Sorting contraction in
(10.4) accommodates repeated targets, and the coherent term retained in
(10.5) is bounded using the complement gap.

\textbf{Proof of Theorem 1.3.}

Fix \(R>0\) and take \(t=L^D\) in (10.2), with \(2D>C+R\). Outside
\(O_{S,\theta,R}(B/L^R)\) centres of each dyadic band, \[
 \mathfrak d_{a,X}
 \ll_{S,\theta,R}\frac aL+
 L^D\sqrt{\frac{X}{aL}}.
\tag{10.10}
\] Here \(a\) and \(B\) differ by at most a factor of two. Cover
\([A/L,A]\) by the bands with upper endpoints \(A, A/2,\ldots\),
stopping when the upper endpoint first lies in \([A/L,2A/L)\). Their
lengths have geometric sum \(O(A)\). All estimates use the same
constants, so their exceptional counts sum to \(O(A/L^R)\). The omitted
initial segment has \(O(A/L)\) centres. This proves the stated
density-one conclusion below \(A\), as well as the sharper terminal-band
exceptional count. Below \(A\), the two contributions to the exceptional
set have sizes \(O(A/L^R)\) and \(O(A/L)\), respectively.

For the relative conclusion, division of (10.10) by
\(\pi_S(X/a)\asymp X/(aL)\) leaves \[
 O_{S,\theta,R}\left(
 \frac{a^2}{X}+L^{D+1/2}\sqrt{\frac aX}\right)=o(1).
\] Thus (1.10) holds throughout the asserted range. \(\square\)

\textbf{Proof of Corollary 1.4.}

On the retained terminal bands, the two error exponents in (1.10), apart
from fixed logarithmic factors, are \(\theta\) and \((1-\theta)/2\).
Their margins below the block-baseline exponent \(1/2\) are
\(1/2-\theta\) and \(\theta/2\). Any smaller positive margin absorbs the
logarithmic factors. \(\square\)

\subsection{Corollary 10.2 -- quantitative sharp density-one
law}\label{corollary-10.2-quantitative-sharp-density-one-law}

If \(1/3<\theta<1/2\), then on each retained dyadic band the number of
centres for which \[
 |\lambda_{j_S(a)}^2-F_{S,a,X}|>C_3B/L
\] is at most \[
 O_{S,\theta}\left(\frac{XL^{C+1}}{B^2}\right)=o(B).
\tag{10.11}
\] Consequently the error is \(O_{S,\theta}(a/L)\) outside
\(o(X^\theta)\) centres below \(X^\theta\).

\textbf{Proof.}

Set \(t=B/(\mu_BL)\) in (10.2) and take \(C_3=C_0+C_1\). Then
\(BL^C/t^2=XL^{C+1}/B^2\), and its ratio to \(B\) tends to zero
uniformly because \(B\ge X^\theta/L\) and \(3\theta>1\). The dyadic
summation and initial segment are handled as above. \(\square\)

\subsection{Corollary 10.3 -- every-centre bound on a sub-square-root
band}\label{corollary-10.3-every-centre-bound-on-a-sub-square-root-band}

For every fixed \(0<\theta<1/2\), every allowed
\(X^\theta/L\le a\le X^\theta\) satisfies \[
 \boxed{
 |\lambda_{j_S(a)}^2-F_{S,a,X}|
 \ll_{S,\theta}\frac aL+
 L^{C'}\left[
   \sqrt{\frac{X}{aL}}+
   X^{1/4}\sqrt{\frac aL}\right].}
\tag{10.12}
\] This is smaller by a positive power than the block baseline
\(\sqrt X/L\).

\textbf{Proof.}

Use \(\epsilon_j\le e_B\) in (10.9), and take the square root of the
corrected operator bound in (10.5): \[
 \mu_Be_B
 \ll L^{C'}\left[
   \sqrt{\frac{X}{BL}}+
   X^{1/4}\sqrt{\frac BL}\right].
\] Replace \(B\) by \(a\) within its dyadic band. The three error
exponents are \(\theta\), \((1-\theta)/2\), and \(1/4+\theta/2\). Their
minimum margin below \(1/2\) is \[
 \min\{\theta/2,(1-2\theta)/4\}>0.
\] This proves the comparison after absorbing logarithmic factors.
Theorem 1.1 gives the sharper error on its stated range. \(\square\)

\section{Scope of the argument}\label{scope-of-the-argument}

Theorem 1.1 identifies every prescribed rank in
\([X^\theta/\log X,X^\theta]\) for \(21/61<\theta<1/2\). The proof
eliminates couplings with spectrally distant modes and bounds the number
of internal eigenvalues that can cross a cluster threshold. The
prime-counting comparison supplies more arithmetic labels in each
cluster than this bound allows to cross. The initial segment below
\(X^\theta/\log X\) is the theorem's only omission among centres up to
\(X^\theta\).

The ordered mean-square argument gives Theorem 1.3 throughout
\(0<\theta<1/2\), using global prime estimates. Its error improves the
positive-star block benchmark by a positive power of \(X\). For
\(\theta>1/3\), Corollary 10.2 gives the sharp \(O(a/\log X)\) error
outside a quantitative exceptional set. Corollary 10.3 gives a weaker
every-centre improvement throughout the full sub-square-root range.

At \(B\asymp\sqrt X\), the frame and squaring factor \(B^2/X\) ceases to
tend to zero, the retained prefix reaches the large-prime cutoff, and
\(\|H_{S,X}\|/\mu_B\) is no longer small. The target-star denominator in
(9.7b) remains separated from zero. Extending the results to the
endpoint requires control of the full boundary block beyond the
smallness estimates used here.

\section*{Formal verification}\label{formal-verification}
\addcontentsline{toc}{section}{Formal verification}

The Palomar registration {[}17, version 1{]} covers the Lean 4
formalization of Theorem 1.3 and Corollary 1.4. The selected
declarations were checked by the Lean kernel and NanoDa. These two
density-one statements constitute the registered verification scope.
Formalization of the sharp every-centre Theorem 1.1 and Corollary 1.2 is
work in progress.

\section*{Declaration of generative AI and AI-assisted technologies in
the manuscript preparation
process}\label{declaration-of-generative-ai-and-ai-assisted-technologies-in-the-manuscript-preparation-process}
\addcontentsline{toc}{section}{Declaration of generative AI and
AI-assisted technologies in the manuscript preparation process}

During the preparation of this work, the author used OpenAI Codex,
including AI-assisted research and coding tools, to support mathematical
exploration, proof-development assistance, manuscript revision, finite
diagnostic design, and Lean 4 formalization. The author reviewed and
edited the output as needed and takes full responsibility for the
content of this manuscript.

\section*{References}\label{references}
\addcontentsline{toc}{section}{References}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  M. Anđelić and C. M. da Fonseca, ``Cover matrices of posets and their
  spectra,'' \emph{Czechoslovak Mathematical Journal} 59 (2009),
  1077--1085. \url{https://doi.org/10.1007/s10587-009-0075-6}
\item
  R. Abiya and G. Ambika, ``Patterns of primes and composites on
  divisibility graph,'' \url{https://arxiv.org/abs/2010.12153}.
\item
  J. L. Merzel, J. Mináč, T. T. Nguyen, and N. D. Tân, ``On divisibility
  relation graphs,'' \url{https://arxiv.org/abs/2507.06873}.
\item
  M. Krivelevich and B. Sudakov, ``The largest eigenvalue of sparse
  random graphs,'' \emph{Combinatorics, Probability and Computing} 12
  (2003), 61--72. \url{https://arxiv.org/abs/math/0106066}
\item
  F. Benaych-Georges, C. Bordenave, and A. Knowles, ``Largest
  eigenvalues of sparse inhomogeneous Erdős--Rényi graphs,''
  \emph{Annals of Probability} 47 (2019), 1653--1676.
  \url{https://arxiv.org/abs/1704.02953}
\item
  J. Alt, R. Ducatez, and A. Knowles, ``Poisson statistics and
  localization at the spectral edge of sparse Erdős--Rényi graphs,''
  \url{https://arxiv.org/abs/2106.12519}.
\item
  A. Frieze and C. E. Tsourakakis, ``High degree vertices, eigenvalues
  and diameter of random Apollonian networks,''
  \url{https://arxiv.org/abs/1104.5259}.
\item
  H. A. Helfgott and M. Radziwiłł, ``Expansion, divisibility and
  parity,'' \emph{Forum of Mathematics, Pi} 11 (2023), e8.
  \url{https://arxiv.org/abs/2103.06853}
\item
  R. A. Horn and C. R. Johnson, \emph{Matrix Analysis}, 2nd ed.,
  Cambridge University Press, 2013.
\item
  G. Dusson, I. M. Sigal, and B. Stamm, ``The Feshbach--Schur map and
  perturbation theory,'' in \emph{Partial Differential Equations,
  Spectral Theory, and Mathematical Physics}, EMS Series of Congress
  Reports (2021), 65--88. \url{https://doi.org/10.4171/ECR/18-1/5}
\item
  L. Guth and J. Maynard, ``New large value estimates for Dirichlet
  polynomials,'' \emph{Annals of Mathematics} 203 (2026), 623--675.
  \url{https://arxiv.org/abs/2405.20552}
\item
  H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory
  I: Classical Theory}, Cambridge University Press, 2007.
\item
  J. Kline, ``A sparser matrix representation of the Mertens function,''
  \emph{Linear Algebra and its Applications} 581 (2019), 354--366.
  \url{https://doi.org/10.1016/j.laa.2019.07.021}.
\item
  J. Kline, ``On the eigenstructure of sparse matrices related to the
  prime number theorem,'' \emph{Linear Algebra and its Applications} 584
  (2020), 409--430. \url{https://doi.org/10.1016/j.laa.2019.09.022}.
\item
  I. A. Shaik, ``Prime-Star Localization and Second-Order Spectra of
  Finite Divisibility Cover Graphs,'' Zenodo, version 1.1 (2026).
  \url{https://doi.org/10.5281/zenodo.22163492}
\item
  R. C. Baker, G. Harman, and J. Pintz, ``The difference between
  consecutive primes, II,'' \emph{Proceedings of the London Mathematical
  Society} (3) 83 (2001), 532--562.
  \url{https://doi.org/10.1112/plms/83.3.532}.
\item
  I. A. Shaik, ``Density-one prescribed-rank spectra of prime-cover
  graphs,'' Palomar Registry, PALOMAR-2026-09-10-000004, version 1
  (2026).
  \url{https://palomar-registry.org/entry?id=PALOMAR-2026-09-10-000004&version=1}.
\end{enumerate}

\end{document}